\documentclass[aps,prl,reprint,10pt,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[
  hypertexnames=false,
  bookmarksnumbered=true,
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdfauthor={Jiaxu Wen},
  pdftitle={Universal First Waveform at a Generic Dispersive Catastrophe with Third- and Fifth-Order Dispersion}
]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\japair}[1]{\langle #1 \rangle}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\supp}{\operatorname{supp}}

\begin{document}

\title{Universal First Waveform at a Generic Dispersive Catastrophe with Third- and Fifth-Order Dispersion}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 1 January 2027}

\begin{abstract}
We prove that near a generic cubic wave-breaking catastrophe of the scalar nonlinear dispersive equation $u_t + a(u)u_x + b\epsilon^2 u_{xxx} + d\epsilon^4 u_{xxxxx} = 0$ on the real line---with arbitrary smooth speed $a$, fixed $b>0$, fixed $d\in\mathbb{R}$ of either sign, and real Schwartz initial data---a fixed fifth-order dispersion leaves the scaling limits of the normalized first waveform and its first spatial derivative unchanged. Specifically, if $(a\circ\phi)'$ attains its negative global minimum at a unique nondegenerate point, then for every $M>0$ and sufficiently small $\epsilon>0$ the smooth solution persists past the classical breaking time $t_c$ through $t_c + C\epsilon^{4/7}M$, and in the critical scales $\epsilon^{2/7}$ (amplitude), $\epsilon^{6/7}$ (space), and $\epsilon^{4/7}$ (time) both the rescaled field and its first spatial derivative converge uniformly on $|X|,|T|\le M$ to the real pole-free four-ray solution $U(X,T)$ of the fourth-order Painlev\'e~I equation. In particular, the maximal smooth lifespan exceeds $t_c$ by an unbounded multiple of $\epsilon^{4/7}$ as $\epsilon\downarrow 0$. Although fifth-order dispersion competes at scaled wavenumbers of order $\epsilon^{-1/7}$ and can reverse the linear group velocity, global skew-symmetry of both odd dispersive operators and the exact inviscid compression lower bound yield a whole-line precritical entry estimate. Combining direct incoming decay of $U$ with an exterior transport-cancelling composite profile across the fold closes a two-stage stability argument without integrability or analyticity, and characterizes $U$ uniquely among Korteweg--de Vries solutions by its incoming energy.
\end{abstract}

\maketitle

\section{Introduction and Main Result}\label{sec:intro}

When a weakly dispersive nonlinear wave approaches its first point of classical gradient catastrophe, dispersion regularizes the overturning front by nucleating a train of oscillations. A central physical question, raised in Dubrovin's universality theory~\cite{Dubrovin2005} and examined numerically for nonintegrable and higher-order dispersive equations~\cite{DubrovinGravaKlein2011}, is whether adding fifth-order dispersion of either sign alters the normalized first waveform emerging at breakup. Here we prove that for any fixed fifth-order coefficient $d\in\R$, arbitrary smooth nonlinear wave speed, and real Schwartz initial data undergoing generic cubic breaking, the answer is strictly negative: the normalized first waveform and its first spatial derivative are completely unchanged by the fifth-order term, converging uniformly on every fixed critical space-time box to the same Painlev\'e~I hierarchy transcendent.

Consider the Cauchy problem on the real line $\R$,
\begin{equation}\label{eq:pde}
\begin{split}
  u_t + a(u)u_x + b\epsilon^2 u_{xxx} + d\epsilon^4 u_{xxxxx} &= 0,\\
  u(x,0) &= \phi(x),
\end{split}
\end{equation}
where $a\in C^\infty(\R;\R)$ is an arbitrary real smooth wave speed, $b>0$ and $d\in\R$ are fixed real constants, $\epsilon>0$ is a small dispersion parameter, and $\phi\in\mathcal{S}(\R;\R)$ is real Schwartz initial data. Define the initial characteristic speed $q := a\circ\phi$ and its spatial slope $h := q' = (a'\circ\phi)\phi'$. Since $\phi$ is Schwartz, $h(\xi)\to 0$ as $|\xi|\to\infty$. Our generic cubic breaking hypothesis is that $h$ attains its negative global minimum at a unique point $\xi_c\in\R$, and that this minimum is nondegenerate:
\begin{equation}\label{eq:cusp-hyp}
  h(\xi_c) < 0, \qquad
  h(\xi) > h(\xi_c) \ \ (\xi\neq \xi_c), \qquad
  h''(\xi_c) > 0.
\end{equation}
Under~\eqref{eq:cusp-hyp}, the dispersionless equation $u^0_t + a(u^0)u^0_x = 0$ with $u^0(x,0)=\phi(x)$ remains globally smooth up to the first breaking time
\begin{equation}\label{eq:crit-point}
\begin{split}
  t_c &:= -\frac{1}{h(\xi_c)} > 0, \qquad
  u_c := \phi(\xi_c), \\
  a_c &:= a(u_c), \qquad
  x_c := \xi_c + t_c a_c.
\end{split}
\end{equation}
Because $a'(u_c)\phi'(\xi_c) = h(\xi_c) = -1/t_c < 0$, both $a'(u_c)$ and $\phi'(\xi_c)$ are nonzero, so $\phi$ admits a smooth local inverse $f$ near $u_c$ satisfying $f(u_c)=\xi_c$. Setting $g := f + t_c a$ near $u_c$ and using real seventh roots, we define the scaling constants
\begin{equation}\label{eq:scales}
\begin{split}
  k &:= -g'''(u_c) = -(f + t_c a)'''(u_c), \qquad
  c := \frac{12b}{a'(u_c)}, \\
  A &:= (c/k^2)^{1/7}, \qquad
  B := kA^3, \qquad
  C := \frac{B}{a'(u_c)A}.
\end{split}
\end{equation}
As verified in Sec.~\ref{sec:entry}, $k$ and $a'(u_c)$ have the same sign for either orientation of the breaking profile, which forces $B>0$ and $C>0$.

Introduce the small parameter $\delta := \epsilon^{2/7}$ and critical space-time coordinates $(X,T)$ centered on the breaking characteristic,
\begin{equation}\label{eq:coords}
\begin{split}
  t &= t_c + C\delta^2 T = t_c + C\epsilon^{4/7} T, \\
  x &= x_c + a_c(t-t_c) + B\delta^3 X,
\end{split}
\end{equation}
together with the normalized field
\begin{equation}\label{eq:vdelta}
  v_\delta(X,T) := \frac{u(x,t;\epsilon) - u_c}{A\delta}.
\end{equation}
Let $U(X,T)$ denote the real smooth global solution constructed by Claeys and Vanlessen~\cite[Theorem~1.1]{ClaeysVanlessen2006} via a four-ray Riemann--Hilbert problem for the second member of the Painlev\'e~I hierarchy (the string equation),
\begin{equation}\label{eq:string}
  X = TU - \frac{U^3}{6}
      - \frac{U_X^2 + 2UU_{XX}}{24}
      - \frac{U_{XXXX}}{240}.
\end{equation}
This distinguished branch simultaneously solves the Korteweg--de Vries (KdV) equation $U_T + U U_X + U_{XXX}/12 = 0$~\cite{Claeys2010,ClaeysGrava2008,DaiLong2023}.

\begin{theorem}[Universal first waveform and gradient]\label{thm:main}
Let $a\in C^\infty(\R;\R)$, $b>0$, $d\in\R$, and $\phi\in\mathcal{S}(\R;\R)$ satisfy~\eqref{eq:cusp-hyp}, and define $(t_c,u_c,a_c,x_c)$ and $(A,B,C)$ by~\eqref{eq:crit-point}--\eqref{eq:scales}. Then for every $M>0$ there exists $\epsilon_0>0$ such that for all $0<\epsilon<\epsilon_0$:
\begin{enumerate}
  \item The Cauchy problem~\eqref{eq:pde} admits a unique smooth solution $u(\cdot,\cdot;\epsilon)$ on $\R\times[0, t_c + C\epsilon^{4/7}M]$ belonging to $C([0,t_c+C\epsilon^{4/7}M]; H^m(\R))$ for every integer $m\ge 0$.
  \item In the critical variables~\eqref{eq:coords}--\eqref{eq:vdelta}, both the normalized field and its first spatial derivative converge uniformly on the box $|X|,|T|\le M$ to $U$ and $U_X$:
  \begin{equation}\label{eq:main-limit}
    \lim_{\epsilon\downarrow 0}
    \sup_{|X|,|T|\le M}
    \big(|v_\delta - U| + |\partial_X v_\delta - U_X|\big) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{mechanism.pdf}
  \caption{Dispersionless breaking geometry and fifth-order dispersion competition (analytic, no simulation). (a) Dispersionless cubic normal form $X = TU - U^3/6$ at $T=-1,0,1$, showing smooth compression ($T=-1$), vertical breaking at $(0,0)$ ($T=0$), and the three-sheeted overturned fold $|X|\le 2\sqrt{2}/3$ ($T=1$, shaded) prior to dispersive regularization. (b) Normalized moving-frame linear group velocity $c_g(\kappa)/b = -3\kappa^2 + 5(d/b)\kappa^4$ versus $\kappa = \epsilon k_{\rm phys}$ for $d/b\in\{-1,0,1\}$. All curves coincide asymptotically with $-3\kappa^2$ in the critical-box regime $K=O(1)$ ($\kappa=O(\delta^{1/2})$, shaded collar), whereas at $K=O(\delta^{-1/2})$ ($\kappa=O(1)$) third- and fifth-order dispersion compete and $c_g$ reverses sign at $\kappa=\sqrt{3b/(5d)}$ for $d>0$, illustrating why local asymptotics alone cannot exclude incoming wave packets.}\label{fig:mechanism}
\end{figure*}

Two immediate physical corollaries follow directly from Theorem~\ref{thm:main}. First, if $t_{\max}(\epsilon)\in(0,\infty]$ denotes the maximal smooth existence time of~\eqref{eq:pde}, then
\begin{equation}\label{eq:lifespan}
  \lim_{\epsilon\downarrow 0}
  \frac{t_{\max}(\epsilon) - t_c}{\epsilon^{4/7}} = +\infty
\end{equation}
in the extended real sense. Thus any large-amplitude singularity of supercritical generalized KdV flows---such as the finite-time blow-up scenarios investigated numerically by Klein and Peter~\cite[Sections~1.3--1.4, Conjecture~4, Section~5]{KleinPeter2013}---cannot occur on the critical breakup scale $t-t_c = O(\epsilon^{4/7})$. Second, the derivative convergence in~\eqref{eq:main-limit} fixes the physical wave-steepening law uniformly across every critical box:
\begin{equation}\label{eq:slope-law}
  u_x(x,t;\epsilon)
  = \frac{A}{B}\epsilon^{-4/7}\big(U_X(X,T) + o(1)\big).
\end{equation}
Figure~\ref{fig:mechanism} contrasts the local breaking geometry with the frequency range in which the fifth derivative changes the direction of propagation. Here $K$ is dual to $X$, and $k_{\rm phys}$ is dual to $x$, so $\kappa=\epsilon k_{\rm phys}=\sqrt{\delta} K/B$.

To place Theorem~\ref{thm:main} cleanly against prior work, note that the critical exponents and the string equation~\eqref{eq:string} were conjectured by Dubrovin~\cite[Section~7, Main Conjecture Part~3, Eq.~(7.17)]{Dubrovin2005} for general Hamiltonian perturbations of hyperbolic conservation laws and explored numerically for generalized KdV and Kawahara equations with both signs of $d$ by Dubrovin, Grava, and Klein~\cite[Sections~1, 5, and~6, Figs.~6.1--6.2]{DubrovinGravaKlein2011}. Rigorous proofs of critical breakup universality were previously achieved in the completely integrable setting via Riemann--Hilbert steepest descent: by Claeys and Grava for the KdV equation with real analytic single-well data~\cite[Assumptions~1.1, Theorem~1.2, Eqs.~(1.11)--(1.15)]{ClaeysGrava2008}, and subsequently for commuting flows of the KdV hierarchy~\cite[Assumptions~1.1, Theorem~1.4, Eqs.~(1.25), (1.31)--(1.32)]{ClaeysGrava2011}. Note that the KdV hierarchy links fifth-order dispersion rigidly to specific nonlinear dispersive terms; adding an independent linear fifth-order operator $d\epsilon^4 u_{xxxxx}$ breaks integrability.

For general nonintegrable scalar equations of the form~\eqref{eq:pde}, Masoero and Raimondo~\cite[Section~3, Eq.~(9), Theorems~4, 6, and~7, Corollary~1]{MasoeroRaimondo2011} established local Sobolev well-posedness and semiclassical approximation on strictly precritical time intervals $[0,t_1]$ with $t_1<t_c$ fixed independently of $\epsilon$. Their fixed-time estimates do not enter the shrinking precritical neighborhood $t_c - t = O(\epsilon^{4/7})$ and cannot cross $t_c$. Our proof bridges this gap without using inverse scattering or analyticity of the initial data $\phi$: we require only smooth $a$, real Schwartz $\phi$, and constant linear dispersive coefficients $b>0$ and $d\in\R$, while also upgrading local pointwise convergence to uniform $C^1$ convergence on every critical box and whole-line $H^2$ convergence to a glued exterior profile.

It is equally important to delineate what Theorem~\ref{thm:main} does \emph{not} claim. Our argument uses the exact skew-symmetry of constant-coefficient odd spatial derivatives; it does not claim uniformity in $d$ as $|d|\to\infty$, nor does it address variable-coefficient or nonlinear dispersion, nor the full general Hamiltonian conjecture of~\cite{Dubrovin2005}. Moreover, the local constant-coefficient structure is essential: nonlocal dispersion such as the Benjamin--Ono equation selects a different universal catastrophe profile (a Pearcey integral) even at a cubic cusp~\cite[Theorem~1.7, Eq.~(1.52)]{BlackstoneMillerMitchell2025}. Likewise, for developed dispersive shocks with step initial data in the non-convex Kawahara equation ($d>0$), wave-number resonance can emit persistent radiation~\cite[Fig.~11]{SprengerHoefer2016}. Theorem~\ref{thm:main} shows that for smooth Schwartz data at the initial breakup scale, the global energy budget rules out any finite incoming radiation into the critical box regardless of the sign of $d$.

The remainder of the paper is organized as follows. Section~\ref{sec:mechanism} explains why local asymptotic matching leaves incoming wave packets undetermined and presents the five-stage global energy roadmap that overcomes this obstruction. Section~\ref{sec:entry} introduces the exact scaled equation and states the whole-line precritical entry theorem (Theorem~\ref{thm:entry}). Section~\ref{sec:incoming} gathers the properties of $U$ and establishes its sharp incoming $L^2$ decay directly from remote-past asymptotics and a KdV energy estimate (Propositions~\ref{prop:tails} and~\ref{prop:incoming}). Section~\ref{sec:gluing} constructs the global composite profile across the fold and proves its exterior transport cancellation (Propositions~\ref{prop:exterior} and~\ref{prop:residual}). Section~\ref{sec:stability} carries out the two-stage stability proof---long-time sharp $L^2$ transfer with a double limit, followed by fixed-window $H^2$ continuation---completing the proof of Theorem~\ref{thm:main}. Section~\ref{sec:uniqueness} deduces sharp $H^3$ incoming bounds for $U-H$ and proves that the incoming energy condition uniquely selects $U$ among KdV solutions (Corollary~\ref{cor:H3-incoming} and Theorem~\ref{thm:uniqueness}), concluding with a discussion of scope and related mechanisms. Complete technical proofs of local continuation, characteristic geometry, the precritical entry bootstrap, tail derivative bounds, and fixed-window $H^2$ energy estimates are provided in Appendices~\ref{app:continuation}--\ref{app:H2}.

\section{Physical Mechanism and Proof Roadmap}\label{sec:mechanism}

Before entering the detailed estimates, it is helpful to understand why a formal multiscale expansion fails to settle universality when $d\neq 0$, and how the global structure of~\eqref{eq:pde} resolves the selection problem.

Write $D := \partial_X$. As derived in Sec.~\ref{sec:entry}, in the critical coordinates~\eqref{eq:coords}--\eqref{eq:vdelta} the PDE~\eqref{eq:pde} becomes the exact rescaled conservation law
\begin{equation}\label{eq:scaled-pde-intro}
  v_T + V_\delta(v) Dv + P_\delta v = 0,
\end{equation}
where $V_\delta(z) = [a(u_c+A\delta z)-a_c]/(a'(u_c)A\delta) \to z$, the linear dispersive operator is
\begin{equation}\label{eq:Pdelta-intro}
  P_\delta := \frac{1}{12}D^3 + \lambda\delta D^5,
  \qquad \lambda := \frac{dC}{B^5},
\end{equation}
and the initial datum $\phi$ is placed at the remote negative scaled time $T_0 = -s_0 := -t_c/(C\delta^2)\to -\infty$.

At formal order $O(1)$ in scaled coordinates, the fifth-order term $\lambda\delta D^5 v$ looks harmlessly small and~\eqref{eq:scaled-pde-intro} reduces to KdV. Two closely related mechanisms show why a purely local asymptotic calculation does not suffice to prove~\eqref{eq:main-limit}:

\emph{High-wavenumber resonance and reversed group velocity.}---The Fourier symbol of $P_\delta$ (with $D\leftrightarrow i\kappa$) is $-i\omega_\delta(\kappa)$, where the linear dispersion relation and group velocity are
\begin{equation}\label{eq:disp-rel}
\begin{split}
  \omega_\delta(\kappa) &= \frac{\kappa^3}{12} - \lambda\delta\kappa^5, \\
  \omega_\delta'(\kappa) &= \kappa^2\Big(\frac{1}{4} - 5\lambda\delta\kappa^2\Big).
\end{split}
\end{equation}
For scaled wavenumbers $|\kappa| \sim \delta^{-1/2} = \epsilon^{-1/7}$, third- and fifth-order dispersion act at equal strength. When $d>0$ (so $\lambda>0$), $\omega_\delta'(\kappa)$ changes sign across $|\kappa| = (20\lambda\delta)^{-1/2}$, allowing short-wave packets to propagate in the opposite direction to KdV oscillations. In numerical experiments for the Kawahara equation with $\epsilon=10^{-2},10^{-3}$~\cite[Section~6, Figs.~6.1--6.2]{DubrovinGravaKlein2011}, oscillations can appear displaced or on the opposite side of the front, raising the question of whether radiation generated by the fifth-order term contaminates the critical box as $\epsilon\downarrow 0$.

\emph{Insufficiency of local matching from remote past.}---Even without nonlinearity, local smallness at a large negative time $-L$ cannot prevent an $O(1)$ wave packet from arriving in the critical box at $T=0$. To see this explicitly, consider the unitary free linear flow $\partial_T \psi + P_\delta \psi = 0$. Prescribe at $T=0$ any nonzero real Schwartz pulse $\psi_0$ whose Fourier transform $\widehat{\psi}_0(\kappa)$ is smooth and supported in $[-\kappa_2,-\kappa_1]\cup[\kappa_1,\kappa_2]$ with $0<\kappa_1<\kappa_2$. For sufficiently small $\delta$, the group velocity satisfies $\omega_\delta'(\kappa)\ge \kappa_1^2/8>0$ throughout $\supp\widehat{\psi}_0$. Evolving backward to $T=-L$ gives
\begin{equation}\label{eq:nonstat}
  \psi(X,-L) = \frac{1}{2\pi}\int_{\R}
  e^{i[\kappa X - L\omega_\delta(\kappa)]}\widehat{\psi}_0(\kappa)\,d\kappa.
\end{equation}
On any fixed compact spatial interval $|X|\le R_c$, once $L\kappa_1^2/8 \ge 2R_c$, the phase derivative satisfies $|\partial_\kappa[\kappa X - L\omega_\delta(\kappa)]| \ge c_0 L$, so repeated integration by parts yields $|\psi(X,-L)| \le C_{N,R_c} L^{-N}$ for every $N\ge 1$, uniformly for sufficiently small $\delta$. Yet unitarity guarantees $\|\psi(\cdot,0)\|_2 = \|\psi_0\|_2 > 0$: the pulse vanishes faster than any power of $L$ on every compact set at $-L$, only to refocus with full $O(1)$ norm inside the observation window at $T=0$. This linear test demonstrates that the incoming criterion must control the error in a \emph{whole-line} norm rather than merely on compact subsets.

\emph{How the global equation resolves selection.}---The nonlinear scalar equation~\eqref{eq:pde} supplies two exact structural facts across the entire real line:
\begin{enumerate}
  \item Both odd operators $D^3$ and $D^5$ are skew-symmetric in $L^2(\R)$, so $P_\delta$ drops out identically from every integer Sobolev energy identity, independently of the sign of $d$ and independently of group-velocity reversals.
  \item For the exact dispersionless solution $Q_\delta$ prior to breaking ($T=-s<0$), the rescaled characteristic speed $W_\delta = V_\delta(Q_\delta)$ satisfies the exact global compression lower bound
  \begin{equation}\label{eq:DW-preview}
    DW_\delta(X,-s) \ge -\frac{1}{s},
    \qquad X\in\R,\quad 0<s\le s_0.
  \end{equation}
\end{enumerate}
Under linearized conservative transport $\partial_T w + D(W_\delta w) + P_\delta w = 0$, the lower bound~\eqref{eq:DW-preview} caps the $L^2$ amplification factor between $-L$ and $-s$ at $(L/s)^{1/2}$, and after $j$ spatial derivatives caps the diagonal amplification exponent at $\beta_j = j + 1/2$. Meanwhile, at $T=-s$, the cubic cusp has amplitude $s^{1/2}$ and width $s^{3/2}$, so the dispersive forcing $D^j P_\delta Q_\delta$ decays in $L^2(\R)$ at rate $s^{-13/4 - 3j/2}$. Integrating against the amplification factor $(r/s)^{\beta_j}$ yields a target error decay rate $\alpha_j = 9/4 + 3j/2$, which strictly outpaces the growth exponent with a positive gap
\begin{equation}\label{eq:gap-preview}
  \alpha_j - \beta_j = \frac{7}{4} + \frac{j}{2} > 0.
\end{equation}
This positive gap closes the precritical approximation all the way from $t=0$ ($T=-s_0$) into a fixed negative scaled time $T=-S_*$ without constructing an outer asymptotic series.

\emph{Five-stage proof roadmap.}---The complete proof executes the following chain:
\begin{enumerate}
  \item \emph{Whole-line precritical entry} (Sec.~\ref{sec:entry}, Appendices~\ref{app:continuation}--\ref{app:entry}): Control $w = v_\delta - Q_\delta$ from $T=-s_0$ to a fixed $T=-S_*$ in $H^3(\R)$ with sharp cusp-scaled decay $\|D^j w(-s)\|_2 \le K s^{-9/4-3j/2}$ ($0\le j\le 3$), proving smooth existence up to $-S_*$ and giving $O(s^{-9/2})$ slope control.
  \item \emph{Direct incoming selection of $U$} (Sec.~\ref{sec:incoming}, Appendix~\ref{app:tails}): Combine the remote-past asymptotics of Claeys~\cite{Claeys2010} with the uniform spatial tail bound of Dai and Long~\cite{DaiLong2023} to obtain $\lim_{s\to\infty} s^{1/2}\|(U-H)(\cdot,-s)\|_2 = 0$, bootstrap seven spatial tail derivatives from the string equation~\eqref{eq:string}, and upgrade the incoming bound via one KdV energy inequality to $\|(U-H)(\cdot,-s)\|_2 \le \frac{1}{21}\|D^3 H(\cdot,-1)\|_2 s^{-9/4}$ for all $s>0$.
  \item \emph{Whole-line gluing across the fold} (Sec.~\ref{sec:gluing}, Appendices~\ref{app:geometry} and~\ref{app:tails}): Outside a fixed interval $[-R,R]$ containing both the fold and $[-M,M]$, $Q_\delta$ and the cubic root $H$ remain single-valued through $T=M$. Setting $p_\delta = U + \eta(Q_\delta - H)$ with a fixed exterior cutoff $\eta$ cancels the non-square-integrable far-field transport $V_\delta(Q_\delta)DQ_\delta \sim |X|^{-1/3}$ identically, yielding $\sup_{[-L,M]}\|R_\delta\|_{H^2(\R)}\to 0$ as $\delta\downarrow 0$ for every fixed $L$.
  \item \emph{Long-time $L^2$ transfer and fixed-window $H^2$ continuation} (Sec.~\ref{sec:stability}, Appendix~\ref{app:H2}): On $[-L,-S]$, an exact conservative relative-energy identity transfers $z = p_\delta - v_\delta$ using only the sharp order-zero exponent $1/(2s)$. Sending $\delta\downarrow 0$ \emph{first} at fixed $L$ removes all $L$-dependent residual constants; sending $L\to\infty$ \emph{second} drives $\|z(-S)\|_2\to 0$. Interpolating at the single time $-S$ against the uniform $H^3$ entry bound upgrades convergence to $\|z(-S)\|_{H^2}\to 0$. On the fixed window $[-S,M]$, an $H^2$ energy bootstrap---depending only on derivatives of the possibly large background speed---propagates $o(1)$ error and smooth existence across the fold to $T=M$.
  \item \emph{Incoming-energy uniqueness} (Sec.~\ref{sec:uniqueness}, Appendix~\ref{app:H2}): Passing to the limit $\delta\downarrow 0$ at fixed $s\ge S_*$ transfers the full $H^3$ decay bounds to $U-H$, yielding $DU(\cdot,-s)\ge -1/s - K_1 s^{-9/2}$ and proving that $U$ is uniquely determined among smooth KdV solutions by the incoming condition $s^{1/2}\|(Y-H)(-s)\|_2\to 0$.
\end{enumerate}

The structure of our global composite ansatz and energy comparison echoes recent matching frameworks in random matrices~\cite[Theorem~1.11, Section~3.6]{ClaeysVanlessen2006Edge} and viscous shock formation~\cite[Sections~3--5, Theorem~5.1]{ChaturvediGraham2022}\cite[Theorem~1.3]{AndersonChaturvediGraham2025}, where an exact exterior solution is glued to an inner universal profile. Here, however, parabolic damping is absent; instead, skew-symmetry and the positive gap~\eqref{eq:gap-preview} close the argument at leading order in a dispersive setting.

\section{Scaled Formulation and Whole-Line Precritical Entry}\label{sec:entry}

We begin by verifying the coordinate algebra and stating the global precritical entry estimate. Let $p := \phi'(\xi_c)$, $a'_c := a'(u_c)$, $q := a\circ\phi$, $F_t(\xi) := \xi + t q(\xi)$, $J_t(\xi) := F_t'(\xi) = 1 + t h(\xi)$, and $g(u) := f(u) + t_c a(u)$ near $u_c$. Throughout, subscripts on $F_t$ and $J_t$ label the time parameter rather than differentiation.

Since $a'_c p = h(\xi_c) = -1/t_c < 0$, both $a'_c$ and $p$ are nonzero and have opposite signs. Differentiating the identity $g(\phi(\xi)) = F_{t_c}(\xi)$ three times at $\xi_c$ gives
\begin{equation}\label{eq:g-derivs}
\begin{split}
  g'(u_c)p &= J_{t_c}(\xi_c) = 0, \\
  g''(u_c)p^2 &= t_c h'(\xi_c) = 0, \\
  g'''(u_c)p^3 &= t_c h''(\xi_c),
\end{split}
\end{equation}
so $g'(u_c) = g''(u_c) = 0$ and
\begin{equation}\label{eq:k-formula}
  k = -g'''(u_c) = -\frac{t_c h''(\xi_c)}{p^3}.
\end{equation}
Because $t_c>0$, $h''(\xi_c)>0$, and $\sgn(-1/p^3)=\sgn(a'_c)$, the quantities $k$, $c=12b/a'_c$, $A=(c/k^2)^{1/7}$, and $a'_c$ all share the same nonzero sign. Consequently $B = kA^3 > 0$, $C = B/(a'_c A) > 0$, and the exact identities
\begin{equation}\label{eq:ABC-ids}
  a'_c A B^2 = 12b, \qquad \frac{bC}{B^3} = \frac{1}{12}
\end{equation}
hold for either orientation of the breaking front.

Define the rescaled wave speed, flux, and dispersive operator
\begin{equation}\label{eq:VGP}
\begin{split}
  V_\delta(z) &:= \frac{a(u_c + A\delta z) - a_c}{a'_c A\delta}, \qquad
  G_\delta(z) := \int_0^z V_\delta(r)\,dr, \\
  P_\delta &:= \frac{1}{12}D^3 + \lambda\delta D^5, \qquad
  \lambda := \frac{dC}{B^5}.
\end{split}
\end{equation}
With $\delta = \epsilon^{2/7}$ (so $\epsilon^2=\delta^7$ and $\epsilon^4=\delta^{14}$) and $u(x,t;\epsilon) = u_c + A\delta v_\delta(X,T)$ in~\eqref{eq:coords}, the chain rule gives $\partial_x = (B\delta^3)^{-1}D$ and $\partial_t|_x = (C\delta^2)^{-1}\partial_T - a_c(B\delta^3)^{-1}D$. Using~\eqref{eq:ABC-ids}, Eq.~\eqref{eq:pde} transforms identically into
\begin{equation}\label{eq:rescaled-pde}
\begin{split}
  \mathcal{E}_\delta(v) &:= v_T + D G_\delta(v) + P_\delta v = 0, \\
  T_0 &= -s_0 := -\frac{t_c}{C\delta^2}.
\end{split}
\end{equation}
The limiting wave speed is $V_0(z)=z$. On any set where $|\delta z|$ is bounded, smoothness of $a$ implies
\begin{equation}\label{eq:Vdelta-bds}
  |V_\delta(z)| \le K|z|, \qquad
  |V_\delta^{(m)}(z)| \le K_m \delta^{m-1} \quad (m\ge 1).
\end{equation}
Here and below we work with $0<\delta\le 1$, and $K, K_m, \dots$ denote positive constants depending only on the fixed datum $(a,b,d,\phi)$ unless extra dependencies are displayed as subscripts.

For each fixed $\epsilon>0$, local Sobolev well-posedness of~\eqref{eq:pde} in $H^m(\R)$ ($m\ge 5$) is established by Masoero and Raimondo~\cite[Section~3, Eq.~(9), Theorem~6]{MasoeroRaimondo2011} (applied with $n=2$, flux speed $-a$, and dispersive coefficients $-b\epsilon^2,-d\epsilon^4$). Because we must continue the smooth solution past $t_c$, we record a clean $W^{1,\infty}$ continuation criterion proved in Appendix~\ref{app:continuation}.

\begin{lemma}[Smooth continuation criterion]\label{lem:continuation}
Fix $\epsilon>0$. The Cauchy problem~\eqref{eq:pde} has a unique maximal smooth solution $u\in \bigcap_{m\ge 0} C([0,t_{\max}(\epsilon)); H^m(\R))$ on a maximal interval $[0,t_{\max}(\epsilon))$ with $t_{\max}(\epsilon)>0$. If $t_1\in(0,t_{\max}(\epsilon)]$ is finite and
\begin{equation}\label{eq:W1inf-crit}
  \sup_{0\le t < t_1} \big(\|u(\cdot,t)\|_\infty + \|u_x(\cdot,t)\|_\infty\big) < \infty,
\end{equation}
then $t_{\max}(\epsilon) > t_1$.
\end{lemma}

Before breaking ($0\le t < t_c$), the hypothesis~\eqref{eq:cusp-hyp} implies $J_t(\xi) = 1 + t h(\xi) \ge 1 - t/t_c > 0$ globally, so $F_t:\R\to\R$ is a global smooth diffeomorphism. The exact dispersionless solution is $u^0(x,t) = \phi(\xi)$ with $F_t(\xi)=x$, and its critical rescaling is
\begin{equation}\label{eq:Q-def}
  Q_\delta(X,T) := \frac{\phi(\xi)-u_c}{A\delta}, \qquad
  W_\delta := V_\delta(Q_\delta) = \frac{q(\xi)-a_c}{a'_c A\delta},
\end{equation}
where $F_t(\xi) = \xi_c + a_c t + B\delta^3 X$ and $t = t_c + C\delta^2 T$. Note that $Q_\delta$ solves $(Q_\delta)_T + W_\delta D Q_\delta = 0$ identically and agrees with $v_\delta$ at $T=-s_0$. Writing $Q, W$ when $\delta$ is understood, we summarize the precritical geometry proved in Appendix~\ref{app:geometry}.

\begin{proposition}[Precritical dispersionless bounds]\label{prop:precrit-Q}
For every $T = -s \in [-s_0, 0)$ and all $X\in\R$,
\begin{equation}\label{eq:DW-lower}
  DW_\delta(X,-s) = C\delta^2\frac{h(\xi)}{1+th(\xi)} \ge -\frac{1}{s}.
\end{equation}
Moreover, for every integer $m\ge 1$ there exists a constant $K_m>0$ independent of $\delta\in(0,1]$ such that for all $1\le s\le s_0$,
\begin{equation}\label{eq:Q-precrit-bds}
\begin{split}
  \|D^m Q_\delta(\cdot,-s)\|_\infty + \|D^m W_\delta(\cdot,-s)\|_\infty
    &\le K_m s^{(1-3m)/2}, \\
  \|D^m Q_\delta(\cdot,-s)\|_2 + \|D^m W_\delta(\cdot,-s)\|_2
    &\le K_m s^{5/4 - 3m/2}.
\end{split}
\end{equation}
\end{proposition}

The key feature of Proposition~\ref{prop:precrit-Q} is that~\eqref{eq:DW-lower} and~\eqref{eq:Q-precrit-bds} hold globally on $\R$ and include all parts of the initial profile away from $\xi_c$, where $J_t$ enjoys a uniform positive lower bound and Schwartz decay controls the tails. These bounds drive our first main analytic estimate: a whole-line entry theorem that advances the exact dispersive solution from $t=0$ into a fixed negative scaled time $T = -S_*$ with sharp cusp-adapted Sobolev decay.

\begin{theorem}[Whole-line precritical entry]\label{thm:entry}
There exist constants $S_*\ge 1$ and $K>0$, independent of $\delta$, such that for all $\delta>0$ with $s_0 = t_c/(C\delta^2) > S_*$, the smooth solution $v_\delta$ of~\eqref{eq:rescaled-pde} exists throughout $[-s_0,-S_*]$ and satisfies
\begin{equation}\label{eq:entry-H3}
  \|D^j(v_\delta - Q_\delta)(\cdot,-s)\|_2 \le K s^{-\alpha_j},
  \qquad \alpha_j := \frac{9}{4} + \frac{3j}{2},
\end{equation}
for every $0\le j\le 3$ and all $S_*\le s\le s_0$. In particular, by one-dimensional interpolation,
\begin{equation}\label{eq:entry-Linf}
\begin{split}
  \|(v_\delta - Q_\delta)(\cdot,-s)\|_\infty &\le K' s^{-3}, \\
  \|D(v_\delta - Q_\delta)(\cdot,-s)\|_\infty &\le K' s^{-9/2}.
\end{split}
\end{equation}
\end{theorem}

The full bootstrap proof of Theorem~\ref{thm:entry} is given in Appendix~\ref{app:entry}; let us highlight its two central ideas here. Setting $w = v_\delta - Q_\delta$, the error starts from $w(-s_0)=0$ and satisfies
\begin{equation}\label{eq:w-eq-main}
\begin{split}
  w_T + P_\delta w + D(Ww) &= -P_\delta Q - DN, \\
  N &= w^2 \int_0^1 (1-r) V_\delta'(Q+rw)\,dr.
\end{split}
\end{equation}
In the $L^2$ energy of $D^j w$, the skew operator $P_\delta$ vanishes identically, the diagonal transport term yields $\langle D^j w, D^{j+1}(Ww)\rangle = (j+1/2)\int DW |D^j w|^2\,dX + \text{lower terms}$, and the exact bound~\eqref{eq:DW-lower} restricts its norm growth rate to $\beta_j/s$ with $\beta_j = j + 1/2$. By~\eqref{eq:Q-precrit-bds}, the source $D^j P_\delta Q$ has $L^2$ norm $O(s^{-\alpha_j - 1}(1+|\lambda|\delta s^{-3}))$, and all off-diagonal linear terms $D^\ell W D^{j+1-\ell} w$ ($\ell\ge 2$) also scale as $s^{-\alpha_j - 1}$. Second, rescaling to the cusp variables $Y = s^{-3/2}X$ and $Z(Y) = s^3 w(s^{3/2}Y,-s)$ converts the bootstrap bounds $s^{\alpha_j}\|D^j w\|_2 \le B_j$ into a uniform $H^3_Y$ bound on $Z$, while $F(Y) = \delta Q(s^{3/2}Y,-s)$ has uniformly bounded derivatives through order four because $\delta s^{1/2}\le (t_c/C)^{1/2}$. Integrating the top nonlinear transport term by parts in $Y$ avoids derivative loss and produces an extra smallness factor $s^{-7/2}$ in the nonlinear energy contribution:
\begin{equation}\label{eq:entry-diff-ineq}
  \frac{dE_j}{dT} \le \frac{\beta_j}{s} E_j
  + s^{-\alpha_j - 1}\!\left(K_j + \sum_{i<j} K_{ji}B_i + K_B s^{-7/2}\right),
\end{equation}
where $E_j = \|D^j w\|_2$. Because $\alpha_j - \beta_j = 7/4 + j/2 > 0$, integrating~\eqref{eq:entry-diff-ineq} from $E_j(-s_0)=0$ improves all four bootstrap bounds by a factor of two once $B_0,\dots,B_3$ and then $S_*$ are chosen large enough, while Lemma~\ref{lem:continuation} guarantees smooth continuation through $T=-S_*$.

\section{The Universal Profile and Its Incoming Decay}\label{sec:incoming}

We now turn to the target waveform $U(X,T)$ and establish the precise spatial tail and incoming $L^2$ estimates needed to connect it to the precritical entry estimate.

Let $U(X,T)$ be the real pole-free smooth solution of the string equation~\eqref{eq:string} constructed in~\cite[Eq.~(1.4), Theorem~1.1, Eqs.~(1.5)--(1.8), Lemma~2.3(iii), Remark~2.4, Section~2]{ClaeysVanlessen2006}. In the four-ray Riemann--Hilbert normalization of~\cite{ClaeysVanlessen2006,Claeys2010,DaiLong2023} (with jump contours directed left to right), the only nonzero Stokes multipliers are $s_0=s_3=s_4=1$, the phase is $\theta(\zeta)=\zeta^{7/2}/105 - T\zeta^{3/2}/3 + X\zeta^{1/2}$, and the field is reconstructed via $U = 2(A_1)_{11} - (A_1)_{12}^2$. As shown in~\cite[Eqs.~(1.4), (1.27)--(1.31)]{Claeys2010}, \cite[Section~3.5.1]{ClaeysGrava2008}, and~\cite[Section~3.1, Eqs.~(3.1)--(3.5)]{DaiLong2023}, this joint four-ray construction produces a smooth solution of the KdV equation
\begin{equation}\label{eq:U-kdv}
  U_T + U DU + \frac{1}{12} D^3 U = 0
\end{equation}
on $\R^2$. Note that the specific four-ray monodromy data are essential: solving the fourth-order ordinary differential equation~\eqref{eq:string} separately at each fixed $T$ would not enforce the evolution~\eqref{eq:U-kdv}.

Let $H(X,T)$ denote the real root of the dispersionless cubic normal form
\begin{equation}\label{eq:cubic}
  X = TH - \frac{H^3}{6}
\end{equation}
wherever this real root is unique---namely, globally on $\R$ for every $T<0$, and on the exterior $|X| > \frac{2\sqrt{2}}{3}T^{3/2}$ for $T\ge 0$. Differentiating~\eqref{eq:cubic} shows that $H$ solves $H_T + H DH = 0$, with
\begin{equation}\label{eq:DH-formula}
  DH(X,T) = \frac{1}{T - H^2/2}.
\end{equation}
In particular, for every negative time $T = -s < 0$, $H$ is globally smooth, satisfies the exact self-similarity
\begin{equation}\label{eq:H-scaling}
  H(X,-s) = s^{1/2} H(s^{-3/2}X, -1),
\end{equation}
and obeys the exact compression lower bound
\begin{equation}\label{eq:DH-lower}
  DH(X,-s) = -\frac{1}{s + H^2/2} \ge -\frac{1}{s},
  \qquad X\in\R.
\end{equation}

The uniform spatial tail asymptotics of $U$ were established by Dai and Long~\cite[Theorem~1, Eqs.~(2.1)--(2.3), Remark~1, Eq.~(2.6)]{DaiLong2023}: there exist constants $\mu_0>0$, $R_1\ge 1$, and $K_0>0$ such that whenever $|X|\ge R_1$ and $\mu := T|X|^{-2/3} \le \mu_0$,
\begin{equation}\label{eq:DL-bound}
  |U(X,T) - H(X,T)| \le K_0 |X|^{-2},
\end{equation}
where $H(X,T) = z_\pm(\mu)|X|^{1/3}/2$ matches the cubic root~\eqref{eq:cubic}. Two consequences of the single parameter condition $\mu\le\mu_0$ are immediate: first, on any fixed time interval $[-L,M]$, the bound~\eqref{eq:DL-bound} holds uniformly for $|X|\ge \max(R_1,(M/\mu_0)^{3/2})$; second, for all negative times $T=-s<0$, one has $\mu<0<\mu_0$, so~\eqref{eq:DL-bound} holds uniformly for $|X|\ge R_1$ with constants $R_1,K_0$ completely independent of $s>0$.

To control the residual of our composite profile in $H^2(\R)$ without ever differentiating a pointwise asymptotic remainder directly, we bootstrap seven spatial derivatives of $Z_0 := U - H$ from the string equation~\eqref{eq:string} alone. The proof, using a local $r^{-1/6}$ rescaling and one-sided Vandermonde interpolation on $[-1,1]$, is given in Appendix~\ref{app:tails}.

\begin{proposition}[Spatial tail derivatives of $U-H$]\label{prop:tails}
Fix $M>0$ and $L\ge 1$, and let $R_{\mathrm{ext}}(M) > \max(R_1, (M/\mu_0)^{3/2}, \frac{2\sqrt{2}}{3}M^{3/2})$. Then $Z_0 := U - H$ satisfies
\begin{equation}\label{eq:tail-derivs}
  |D^j Z_0(X,T)| \le K_{L,M,j} |X|^{-2 + j/6},
  \qquad 0\le j\le 7,
\end{equation}
uniformly for all $T\in[-L,M]$ and all $|X|\ge R_{\mathrm{ext}}(M)$.
\end{proposition}

Notice why the threshold $j=7$ in~\eqref{eq:tail-derivs} is sharp enough for our fifth-order PDE: at $j=7$, the exponent is $-2 + 7/6 = -5/6 < -1/2$, so $D^j Z_0$ is square-integrable on the tails through seventh order.

We now establish the incoming $L^2$ decay of $U - H$ as $T = -s \to -\infty$ via one direct, self-contained proof that uses only properties of $U$ itself~\cite{Claeys2010,DaiLong2023} and a single KdV energy inequality---with no appeal to integrable PDE asymptotics for an auxiliary Cauchy problem.

\begin{proposition}[Incoming $L^2$ decay of $U-H$]\label{prop:incoming}
The difference $Z_0 = U - H$ satisfies
\begin{equation}\label{eq:incoming-weak}
  \lim_{s\to\infty} s^{1/2}\|(U-H)(\cdot,-s)\|_2 = 0,
\end{equation}
and moreover obeys the sharp global bound
\begin{equation}\label{eq:incoming-sharp}
  \|(U-H)(\cdot,-s)\|_2
  \le \frac{\|D^3 H(\cdot,-1)\|_2}{21}\, s^{-9/4}
\end{equation}
for every $s>0$.
\end{proposition}

\begin{proof}
We first prove~\eqref{eq:incoming-weak}. By Claeys~\cite[Theorem~1.2, Eqs.~(1.7)--(1.8), Remark~1.3]{Claeys2010}, there exist constants $S_0\ge 1$ and $K_1>0$ such that for all $s\ge S_0$ and all $X\in\R$ (uniformly in the similarity coordinate $X/s^{3/2}$),
\begin{equation}\label{eq:Cl-bound}
  |Z_0(X,-s)| = |U(X,-s) - H(X,-s)| \le K_1 s^{-1}.
\end{equation}
On the other hand, for every $s>0$ and $|X|\ge R_1$, Eq.~\eqref{eq:DL-bound} gives $|Z_0(X,-s)| \le K_0 |X|^{-2}$ independently of $s$. For $s\ge \max(S_0, R_1^2)$, split the $L^2$ integral at $|X| = s^{1/2}\ge R_1$:
\begin{equation}\label{eq:split-L2}
\begin{split}
  \|Z_0(\cdot,-s)\|_2^2
  &\le \int_{|X|\le s^{1/2}} K_1^2 s^{-2}\,dX \\
  &\quad + \int_{|X|> s^{1/2}} K_0^2 |X|^{-4}\,dX \\
  &= 2K_1^2 s^{-3/2} + \frac{2}{3} K_0^2 s^{-3/2}.
\end{split}
\end{equation}
Hence $\|Z_0(\cdot,-s)\|_2 \le K_2 s^{-3/4}$ for all $s\ge \max(S_0,R_1^2)$, so $s^{1/2}\|Z_0(\cdot,-s)\|_2 \le K_2 s^{-1/4}\to 0$, proving~\eqref{eq:incoming-weak}.

To upgrade~\eqref{eq:incoming-weak} to the sharp bound~\eqref{eq:incoming-sharp} for every $s>0$, subtract $H_T + H DH = 0$ from~\eqref{eq:U-kdv} on $\R\times(-\infty,0)$ to obtain
\begin{equation}\label{eq:Z0-pde}
  (Z_0)_T + D\!\left(H Z_0 + \frac{1}{2}Z_0^2\right)
  + \frac{1}{12} D^3 Z_0 = -\frac{1}{12} D^3 H.
\end{equation}
Fix $0 < s < L$. On the compact time interval $[-L,-s]$, $H$ and $U$ are globally smooth, $H$ satisfies $|D^m H| \le K_{L,s,m}\japair{X}^{1/3-m}$ (from~\eqref{eq:cubic} and~\eqref{eq:DH-formula}), and Proposition~\ref{prop:tails} yields $|D^j Z_0| \le K_{L,s,j}\japair{X}^{-2+j/6}$ for $0\le j\le 7$. Thus every term in~\eqref{eq:Z0-pde} lies in $C([-L,-s];L^2(\R))$, and the boundary quantities $H Z_0^2 = O(|X|^{-11/3})$, $Z_0^3 = O(|X|^{-6})$, $Z_0 D^2 Z_0 = O(|X|^{-11/3})$, and $(DZ_0)^2 = O(|X|^{-11/3})$ all vanish as $|X|\to\infty$. Pairing~\eqref{eq:Z0-pde} with $Z_0$ in $L^2(\R)$ and integrating by parts therefore gives
\begin{equation}\label{eq:Z0-energy}
  \frac{1}{2}\frac{d}{dT}\|Z_0\|_2^2
  = -\frac{1}{2}\int_{\R} DH\, Z_0^2\,dX
    - \frac{1}{12}\int_{\R} Z_0 D^3 H\,dX,
\end{equation}
because the cubic flux $\int D(Z_0^3/3)\,dX$ and the skew dispersive pairing $\int Z_0 D^3 Z_0\,dX$ both vanish identically.

By~\eqref{eq:DH-lower}, $-\frac{1}{2}DH(X,-r) \le \frac{1}{2r}$ at $T=-r<0$. By~\eqref{eq:H-scaling},
\begin{equation*}
  D^3 H(X,-r) = r^{-4} (D^3 H)(r^{-3/2}X, -1),
\end{equation*}
and changing variables $Y = r^{-3/2}X$ gives
\begin{equation}\label{eq:D3H-L2}
  \|D^3 H(\cdot,-r)\|_2 = r^{-13/4}\|D^3 H(\cdot,-1)\|_2 < \infty,
\end{equation}
where finiteness follows from $|D^3 H(Y,-1)| = O(\japair{Y}^{-8/3})$. Substituting~\eqref{eq:DH-lower} and~\eqref{eq:D3H-L2} into~\eqref{eq:Z0-energy} and applying Cauchy--Schwarz yields, for any regularizer $\nu>0$ and $N_\nu(T) := (\|Z_0(T)\|_2^2 + \nu^2)^{1/2}$,
\begin{equation*}
  \frac{dN_\nu}{dT}
  \le \frac{1}{2(-T)}N_\nu
    + \frac{\|D^3 H(\cdot,-1)\|_2}{12}(-T)^{-13/4}.
\end{equation*}
Multiplying by $(-T)^{1/2}$ gives
\begin{equation*}
  \frac{d}{dT}\!\left((-T)^{1/2}N_\nu(T)\right)
  \le \frac{\|D^3 H(\cdot,-1)\|_2}{12}(-T)^{-11/4}.
\end{equation*}
Integrating over $T\in[-L,-s]$ (setting $r=-T$), sending $\nu\downarrow 0$, and then letting $L\to\infty$ using~\eqref{eq:incoming-weak} yields
\begin{equation*}
\begin{split}
  s^{1/2}\|Z_0(\cdot,-s)\|_2
  &\le \frac{\|D^3 H(\cdot,-1)\|_2}{12}\int_s^\infty r^{-11/4}\,dr \\
  &= \frac{\|D^3 H(\cdot,-1)\|_2}{12}\cdot\frac{4}{7}\,s^{-7/4},
\end{split}
\end{equation*}
which divides by $s^{1/2}$ to establish~\eqref{eq:incoming-sharp}.
\end{proof}

\section{Whole-Line Gluing Across the Fold}\label{sec:gluing}

For $T>0$, the dispersionless solution $Q_\delta$ overturns inside a bounded scaled spatial interval around the origin (Fig.~\ref{fig:mechanism}(a)), so one cannot compare $v_\delta$ directly to $Q_\delta$ across the breaking time. Conversely, comparing $v_\delta$ directly to $U$ on the entire real line is impossible because $U(X,T) \sim -(6X)^{1/3}$ grows at spatial infinity whereas $v_\delta(X,T) \to -u_c/(A\delta)$ as $|X|\to\infty$. Even more subtly, the exterior transport term $V_\delta(Q_\delta)DQ_\delta$ has limiting size $|X|^{-1/3}$, which is not in $L^2(\R)$.

The resolution is to glue $U$ inside the fold to the \emph{actual} single-valued dispersionless exterior $Q_\delta$, retaining the tail correction $Z_0 = U - H$. First we record the exterior geometry of $Q_\delta$ across $[-L,M]$, proved in Appendix~\ref{app:geometry}.

\begin{proposition}[Exterior branches and compact convergence]\label{prop:exterior}
Fix $M>0$. There exists $R_0 = R_0(M) \ge \max(1, R_{\mathrm{ext}}(M))$ (independent of $L$ and $\delta$) such that for every $L\ge 1$ there is $\delta_0(L,M)>0$ with the following properties for all $0<\delta\le\delta_0(L,M)$:
\begin{enumerate}
  \item For $T\in[-L,M]$ and $|X|\ge R_0(M)$, the characteristic equation $F_t(\xi) = \xi_c + a_c t + B\delta^3 X$ admits a unique real solution $\xi=\xi(X,T)$ with $J_t(\xi)>0$, defining $Q_\delta$ and $W_\delta=V_\delta(Q_\delta)$ smoothly on $\{|X|\ge R_0(M)\}\times[-L,M]$ (and globally on $\R\times[-L,0)$).
  \item Uniformly on $\{|X|\ge R_0(M)\}\times[-L,M]$,
  \begin{equation}\label{eq:exterior-bds}
  \begin{split}
    |Q_\delta| + |W_\delta| &\le K_{L,M} \japair{X}^{1/3}, \\
    |D^m Q_\delta| + |D^m W_\delta| &\le K_{L,M,m}\japair{X}^{1/3-m}
    \quad (m\ge 1),
  \end{split}
  \end{equation}
  where $\japair{X} := (1+X^2)^{1/2}$.
  \item As $\delta\downarrow 0$, $Q_\delta\to H$ in $C^\infty$ on every compact subset of $(\R\times[-L,0))\cup(\{|X|\ge R_0(M)\}\times[-L,M])$. In particular, $H$ satisfies~\eqref{eq:exterior-bds} on the same exterior region.
\end{enumerate}
\end{proposition}

Fix $M>0$ and choose a radius $R > \max(R_0(M), M)$ independent of $L$ and $\delta$. Pick a fixed smooth exterior cutoff $\eta\in C^\infty(\R;[0,1])$ satisfying
\begin{equation}\label{eq:eta-def}
  \eta(X) = 0 \ \ (|X|\le R), \qquad
  \eta(X) = 1 \ \ (|X|\ge 2R).
\end{equation}
For any $L\ge 1$ and $0<\delta\le\delta_0(L,M)$, define the global composite comparison profile on $\R\times[-L,M]$ by
\begin{equation}\label{eq:pdelta-def}
  p_\delta(X,T) := U(X,T) + \eta(X)\big(Q_\delta(X,T) - H(X,T)\big),
\end{equation}
with the product understood to vanish identically for $|X|\le R$ (no continuation of any multivalued branch enters the fold). Let
\begin{equation}\label{eq:Rdelta-def}
  R_\delta := \mathcal{E}_\delta(p_\delta)
  = (p_\delta)_T + V_\delta(p_\delta) D p_\delta + P_\delta p_\delta
\end{equation}
be its residual in~\eqref{eq:rescaled-pde}.

Observe four crucial structural features of $p_\delta$:
\begin{itemize}
  \item $p_\delta$ does not depend on the auxiliary past horizon $L$ where time intervals overlap.
  \item $p_\delta \equiv U$ throughout $[-R,R]\times[-L,M]$, hence on the entire target box $[-M,M]^2$.
  \item On the far field $|X|\ge 2R$, $p_\delta = Q_\delta + Z_0$ with $Z_0 = U - H$, so $p_\delta$ approaches the exact same constant $-u_c/(A\delta)$ as $v_\delta$ as $|X|\to\infty$.
  \item For each fixed $\delta$ and $L$, $p_\delta + u_c/(A\delta) \in C([-L,M]; H^7(\R))$ and $\partial_T p_\delta \in C([-L,M]; H^2(\R))$, by~\eqref{eq:tail-derivs}, \eqref{eq:U-kdv}, and the Schwartz decay of $\phi$ away from $\xi_c$.
\end{itemize}

The decisive algebraic miracle of~\eqref{eq:pdelta-def} is that the non-square-integrable exterior transport cancels identically on $|X|\ge 2R$.

\begin{proposition}[Uniform bounds and $H^2$ residual decay]\label{prop:residual}
Fix $M>0$ and $L\ge 1$. Then for all sufficiently small $\delta>0$,
\begin{equation}\label{eq:pdelta-unif}
  \sup_{-L\le T\le M}
  \left(\delta\|p_\delta\|_\infty
  + \sum_{j=1}^3 \|D^j p_\delta\|_\infty\right) \le K_{L,M},
\end{equation}
and the residual~\eqref{eq:Rdelta-def} satisfies the uniform tail bound
\begin{equation}\label{eq:Rdelta-tail}
  \sup_{-L\le T\le M} |D^j R_\delta(X,T)|
  \le K_{L,M} |X|^{-5/6}
\end{equation}
for all $|X|\ge 2R$ and $0\le j\le 2$. Consequently, at fixed $L$ and $M$,
\begin{equation}\label{eq:Rdelta-H2}
  \lim_{\delta\downarrow 0}
  \sup_{-L\le T\le M} \|R_\delta(\cdot,T)\|_{H^2(\R)} = 0.
\end{equation}
\end{proposition}

\begin{proof}[Proof (key cancellation; full tail check in Appendix~\ref{app:tails})]
On $|X|\le 2R$, Proposition~\ref{prop:exterior} gives $Q_\delta\to H$ in $C^\infty$ and hence $p_\delta\to U$ in $C^\infty$ uniformly on $[-2R,2R]\times[-L,M]$. On $|X|\ge 2R$, $|\delta Q_\delta| = |(\phi(\xi)-u_c)/A| \le K$, $|\delta Z_0| \le K_{L,M}|X|^{-2}$, and~\eqref{eq:exterior-bds} plus~\eqref{eq:tail-derivs} bound $D^j(Q_\delta + Z_0)$ uniformly for $1\le j\le 3$, yielding~\eqref{eq:pdelta-unif}.

For~\eqref{eq:Rdelta-tail}, evaluate $R_\delta$ on the exterior $|X|\ge 2R$, where $p_\delta = Q_\delta + Z_0$. Using the \emph{exact} dispersionless equation $(Q_\delta)_T = -V_\delta(Q_\delta)DQ_\delta$, we obtain
\begin{equation}\label{eq:Rdelta-exact}
\begin{split}
  R_\delta &= (Z_0)_T + P_\delta(Q_\delta + Z_0)
              + V_\delta(Q_\delta + Z_0) DZ_0 \\
           &\quad + \big[V_\delta(Q_\delta + Z_0) - V_\delta(Q_\delta)\big] D Q_\delta,
\end{split}
\end{equation}
while subtracting $H_T + H DH = 0$ from~\eqref{eq:U-kdv} expresses $(Z_0)_T$ purely spatially as
\begin{equation}\label{eq:Z0t-exact}
  (Z_0)_T = -H DZ_0 - Z_0 DH - Z_0 DZ_0 - \frac{1}{12}D^3(H+Z_0).
\end{equation}
In~\eqref{eq:Rdelta-exact}, the leading transport $V_\delta(Q_\delta)DQ_\delta$ has cancelled identically. Every remaining term either contains a factor of $Z_0$ (or its derivatives) or is a higher-order dispersive derivative of $Q_\delta$ or $H$. Differentiating~\eqref{eq:Rdelta-exact}--\eqref{eq:Z0t-exact} up to twice using~\eqref{eq:Vdelta-bds}, \eqref{eq:tail-derivs}, and~\eqref{eq:exterior-bds} (detailed term-by-term in Appendix~\ref{app:tails}) shows that the slowest decaying piece is $D^2(\lambda\delta D^5 Z_0) = O_{L,M}(|X|^{-2+7/6}) = O_{L,M}(|X|^{-5/6})$, establishing~\eqref{eq:Rdelta-tail}.

Since $|X|^{-5/6}\in L^2(|X|\ge 2R)$, given any $\varepsilon>0$ we may pick $A_0\ge 2R$ so large that $\sup_{[-L,M]}\|R_\delta\|_{H^2(|X|\ge A_0)} < \varepsilon/2$ for all small $\delta$. On the fixed compact set $[-A_0,A_0]\times[-L,M]$, $p_\delta\to U$ smoothly, $V_\delta(z)\to z$ smoothly, and $\lambda\delta D^5 p_\delta\to 0$ smoothly, so $R_\delta\to U_T + U DU + \frac{1}{12}D^3 U = 0$ in $C^\infty([-A_0,A_0]\times[-L,M])$. Thus $\sup_{[-L,M]}\|R_\delta\|_{H^2(|X|\le A_0)} < \varepsilon/2$ for all sufficiently small $\delta$, proving~\eqref{eq:Rdelta-H2}.
\end{proof}

Crucially, no smallness assumption on the fifth-order operator acting on an unknown high-frequency error is ever required in Proposition~\ref{prop:residual}: the operator $\lambda\delta D^5$ acts only on the explicit, smoothly controlled comparison profile $p_\delta$.

\section{Two-Stage Stability and Proof of Theorem~\ref{thm:main}}\label{sec:stability}

We now connect the precritical entry estimate (Theorem~\ref{thm:entry}) to the target box $[-M,M]^2$ in two stages. Fix $M>0$ and let $S_*$ be given by Theorem~\ref{thm:entry}. Fix a single intermediate negative scaled time
\begin{equation}\label{eq:S-fix}
  S \ge \max(S_*, M, 1),
\end{equation}
and keep $R > \max(R_0(M), M)$ and $\eta$ fixed as in~\eqref{eq:eta-def}.

\subsection{Stage 1: Sharp $L^2$ transfer on $[-L,-S]$ and the double limit}\label{subsec:stage1}

Why not propagate the $H^2$ norm directly across $[-L,-S]$? Because the $L$-dependent constants in $R_\delta$ and $p_\delta$ would fight a non-sharp exponential growth rate if we used crude higher-derivative estimates on an arbitrarily long interval $[-L,-S]$. Instead, we propagate \emph{only} the $L^2$ norm on $[-L,-S]$ using the sharp compression exponent $1/(2s)$, take $\delta\downarrow 0$ at fixed $L$ \emph{before} letting $L\to\infty$, and then recover $H^2$ convergence at the single fixed instant $T=-S$ by interpolating against the uniform $H^3$ bound already supplied by Theorem~\ref{thm:entry}.

\begin{proposition}[Strong $H^2$ convergence at the fixed time $-S$]\label{prop:stage1}
For every fixed $S \ge \max(S_*, M, 1)$,
\begin{equation}\label{eq:stage1-limit}
  \lim_{\delta\downarrow 0} \|(v_\delta - p_\delta)(\cdot,-S)\|_{H^2(\R)} = 0.
\end{equation}
\end{proposition}

\begin{proof}
Fix any auxiliary horizon $L > S$ and take $\delta > 0$ small enough that $s_0 = t_c/(C\delta^2) > L$ and Propositions~\ref{prop:exterior}--\ref{prop:residual} hold on $[-L,M]$. Both $v_\delta$ and $p_\delta$ exist smoothly on $\R\times[-L,-S]$ by Theorem~\ref{thm:entry} and~\eqref{eq:pdelta-def}. Put $z := p_\delta - v_\delta$.

Since $Q_\delta$ and $H$ are globally defined on $\R\times[-L,-S]$, the identity
\begin{equation}\label{eq:p-minus-Q}
  p_\delta - Q_\delta = Z_0 + (1-\eta)(H - Q_\delta)
\end{equation}
holds everywhere on $\R\times[-L,-S]$. Because $1-\eta$ is supported in $[-2R,2R]$, Proposition~\ref{prop:exterior} implies $\|(1-\eta)(H-Q_\delta)\|_{C([-L,-S];H^3(\R))}\to 0$ as $\delta\downarrow 0$. Meanwhile, smoothness of $U,H$ and~\eqref{eq:tail-derivs} give $\|Z_0\|_{C([-L,-S];H^3(\R))}\le K_{L,M}$. Combining~\eqref{eq:p-minus-Q} with Theorem~\ref{thm:entry} (noting $z = (p_\delta - Q_\delta) - (v_\delta - Q_\delta)$) yields three immediate bounds for all small $\delta$:
\begin{enumerate}
  \item $\|z\|_{L^\infty(\R\times[-L,-S])} \le K_{L,M}$.
  \item At the left endpoint $T=-L$,
  \begin{equation}\label{eq:z-at-L}
    \limsup_{\delta\downarrow 0} \|z(\cdot,-L)\|_2
    \le K L^{-9/4} + \|(U-H)(\cdot,-L)\|_2,
  \end{equation}
  where $K$ is the $L$-independent constant from~\eqref{eq:entry-H3}.
  \item At the right endpoint $T=-S$, because~\eqref{eq:p-minus-Q} at $T=-S$ is independent of $L$,
  \begin{equation}\label{eq:z-H3-at-S}
    \|z(\cdot,-S)\|_{H^3(\R)} \le K_{S,M}
  \end{equation}
  uniformly in small $\delta$, with $K_{S,M}$ independent of $L$.
\end{enumerate}

We next derive the exact conservative relative-energy identity for $z$. Writing $p_\delta = v_\delta + z$ and subtracting~\eqref{eq:rescaled-pde} from~\eqref{eq:Rdelta-def} gives
\begin{equation}\label{eq:z-pde}
  z_T + P_\delta z + D\big[G_\delta(v_\delta + z) - G_\delta(v_\delta)\big] = R_\delta.
\end{equation}
Introduce the flux primitive
\begin{equation}\label{eq:B-prim}
  \mathcal{B}(v,z) := \int_0^z \big[G_\delta(v+r) - G_\delta(v)\big]\,dr.
\end{equation}
Then $\mathcal{B}_z(v,z) = G_\delta(v+z) - G_\delta(v)$, and since $G_\delta'=V_\delta$, Fubini's theorem gives
\begin{equation}\label{eq:Bv-id}
\begin{split}
  \mathcal{B}_v(v,z)
  &= \int_0^z \big[V_\delta(v+r) - V_\delta(v)\big]\,dr \\
  &= \int_0^z \int_0^r V_\delta'(v+\rho)\,d\rho\,dr \\
  &= z^2 \int_0^1 (1-\theta) V_\delta'(v + \theta z)\,d\theta.
\end{split}
\end{equation}
At fixed $\delta$, both $v_\delta + u_c/(A\delta)$ and $p_\delta + u_c/(A\delta)$ lie in $C([-L,-S];H^7(\R))$, so $z\in C([-L,-S];H^7(\R))$ and $v_\delta$ is bounded. Integrating by parts, all boundary terms vanish, $\langle z, P_\delta z\rangle = 0$, and
\begin{equation*}
\begin{split}
  \int_{\R} z D\big[G_\delta(v_\delta+z) - G_\delta(v_\delta)\big]\,dX
  &= -\int_{\R} Dz\,\mathcal{B}_z(v_\delta,z)\,dX \\
  &= \int_{\R} Dv_\delta\,\mathcal{B}_v(v_\delta,z)\,dX,
\end{split}
\end{equation*}
using $D[\mathcal{B}(v_\delta,z)] = Dv_\delta\,\mathcal{B}_v + Dz\,\mathcal{B}_z$. Pairing~\eqref{eq:z-pde} with $z$ therefore yields the exact identity
\begin{equation}\label{eq:rel-energy}
\begin{split}
  \frac{1}{2}\frac{d}{dT}\|z\|_2^2
  &= \int_{\R} z R_\delta\,dX \\
  &\quad - \int_{\R} z^2 Dv_\delta
     \int_0^1 (1-\theta)V_\delta'(v_\delta + \theta z)\,d\theta\,dX.
\end{split}
\end{equation}
Remarkably, no spatial derivative of $z$ or $p_\delta$ appears on the right-hand side of~\eqref{eq:rel-energy}.

We compare the integrand in~\eqref{eq:rel-energy} to $DW_\delta = DQ_\delta\,V_\delta'(Q_\delta)$ for $s = -T \in [S,L]$. Because $u_c + A\delta(v_\delta + \theta z) = \phi(\xi) + A\delta(v_\delta - Q_\delta) + \theta A\delta z$, taking $\delta$ small enough (depending on $L$) that $|A|\delta K_{L,M} \le 1$ confines the argument of $a$ to a fixed compact interval $[-R_a,R_a]$ \emph{independent of $L$ and $\delta$}. On this compact range,~\eqref{eq:Vdelta-bds} holds with constants $K$ independent of $L$. Hence, uniformly in $X\in\R$ and $\theta\in[0,1]$,
\begin{equation}\label{eq:drift-diff}
\begin{split}
  \big|Dv_\delta\,V_\delta'(v_\delta+\theta z) &- DW_\delta\big| \\
  &\le K|Dv_\delta - DQ_\delta| \\
  &\quad + K\delta|DQ_\delta|\big(|v_\delta - Q_\delta| + |z|\big) \\
  &\le K_1 s^{-9/2} + K_{L,M}\delta s^{-1},
\end{split}
\end{equation}
where we used~\eqref{eq:Q-precrit-bds} ($\|DQ_\delta\|_\infty \le K s^{-1}$),~\eqref{eq:entry-Linf} ($\|v_\delta-Q_\delta\|_\infty \le K' s^{-3}$ and $\|Dv_\delta-DQ_\delta\|_\infty \le K' s^{-9/2}$), and $\delta s^{-4} = (\delta s^{1/2})s^{-9/2} \le (t_c/C)^{1/2} s^{-9/2}$. Notice carefully that $K_1$ is independent of $L$ and $\delta$.

Inserting~\eqref{eq:DW-lower} and~\eqref{eq:drift-diff} into~\eqref{eq:rel-energy} (with $\int_0^1 (1-\theta)\,d\theta = 1/2$) and regularizing $\|z\|_2$ as $(\|z\|_2^2 + \nu^2)^{1/2}$ before sending $\nu\downarrow 0$ yields the sharp $L^2$ differential inequality on $[-L,-S]$:
\begin{equation}\label{eq:z-gronwall-ode}
  \frac{d}{dT}\|z\|_2
  \le \left(\frac{1}{2s} + \frac{K_1}{2}s^{-9/2}
      + \frac{K_{L,M}\delta}{2s}\right)\|z\|_2
      + \|R_\delta\|_2.
\end{equation}
Define the integrating exponent $\mu_\delta(s) := \int_S^s \big[\frac{1+K_{L,M}\delta}{2r} + \frac{K_1}{2}r^{-9/2}\big]\,dr$. For $r\in[S,L]$,
\begin{equation*}
  0 \le \mu_\delta(r) \le \mu_\delta(L)
  \le \frac{1+K_{L,M}\delta}{2}\ln\!\left(\frac{L}{S}\right)
      + K' S^{-7/2},
\end{equation*}
with $K' := K_1/7$ independent of $L$ and $\delta$. Integrating~\eqref{eq:z-gronwall-ode} from $-L$ to $-S$ gives
\begin{equation}\label{eq:z-integrated}
\begin{split}
  \|z(\cdot,-S)\|_2
  &\le e^{K' S^{-7/2}}\!\left(\frac{L}{S}\right)^{\frac{1+K_{L,M}\delta}{2}} \\
  &\quad \times \left(\|z(\cdot,-L)\|_2
        + (L-S)\sup_{[-L,-S]}\|R_\delta\|_2\right).
\end{split}
\end{equation}

Now take the double limit in the decisive order. First, hold $L>S$ \emph{fixed} and let $\delta\downarrow 0$. By~\eqref{eq:Rdelta-H2}, $\sup_{[-L,-S]}\|R_\delta\|_2\to 0$, and $K_{L,M}\delta\to 0$. Using~\eqref{eq:z-at-L}, Eq.~\eqref{eq:z-integrated} gives
\begin{equation}\label{eq:after-delta-limit}
\begin{split}
  \limsup_{\delta\downarrow 0}\|z(\cdot,-S)\|_2
  &\le e^{K' S^{-7/2}}\!\left(\frac{L}{S}\right)^{1/2} \\
  &\quad \times \big[K L^{-9/4} + \|(U-H)(\cdot,-L)\|_2\big].
\end{split}
\end{equation}
All $L$-dependent constants from $R_\delta$ and $p_\delta$ have vanished. Because the left-hand side of~\eqref{eq:after-delta-limit} is independent of $L$, we now send $L\to\infty$. By Proposition~\ref{prop:incoming}, the right-hand side is $O_S(L^{-7/4})\to 0$ (in fact~\eqref{eq:incoming-weak} already suffices). Hence $\lim_{\delta\downarrow 0}\|z(\cdot,-S)\|_2 = 0$.

Finally, apply one-dimensional Sobolev interpolation at the single fixed instant $T=-S$ together with the uniform $H^3$ bound~\eqref{eq:z-H3-at-S}:
\begin{equation}\label{eq:H2-interp-S}
  \|z(\cdot,-S)\|_{H^2(\R)}
  \le C_0 \|z(\cdot,-S)\|_2^{1/3}\|z(\cdot,-S)\|_{H^3(\R)}^{2/3}
  \longrightarrow 0
\end{equation}
as $\delta\downarrow 0$. This proves~\eqref{eq:stage1-limit}.
\end{proof}

\subsection{Stage 2: Fixed-window $H^2$ continuation and proof of Theorem~\ref{thm:main}}\label{subsec:stage2}

We now advance from $T=-S$ across the fold to $T=M$ on the fixed time interval $[-S,M]$. Put $e := v_\delta - p_\delta$ on the intersection of $[-S,M]$ with the maximal smooth lifespan of $v_\delta$. Subtracting~\eqref{eq:Rdelta-def} from~\eqref{eq:rescaled-pde} yields
\begin{equation}\label{eq:e-pde}
\begin{split}
  e_T + P_\delta e + V_\delta(p_\delta + e)De
  &= -\big[V_\delta(p_\delta + e) - V_\delta(p_\delta)\big] D p_\delta \\
  &\quad - R_\delta.
\end{split}
\end{equation}
A subtle technical point must be respected here: on $[-S,M]$, the background velocity $F := V_\delta(p_\delta + e)$ can have $L^\infty$ norm as large as $O(\delta^{-1})$ because $p_\delta$ connects to the far-field constant $-u_c/(A\delta)$. Nevertheless, \emph{only spatial derivatives} of $F$ enter the $H^2$ energy identity, and those derivatives are uniformly bounded on $[-S,M]$ by~\eqref{eq:pdelta-unif} and the bootstrap bound $\|e\|_{H^2}\le 1$. Appendix~\ref{app:H2} verifies this carefully to obtain the following differential inequality.

\begin{proposition}[Fixed-window $H^2$ energy inequality]\label{prop:stage2-energy}
There exists a constant $K_{S,M}>0$, independent of small $\delta$, such that on any subinterval $[-S,T_1]\subset[-S,M]$ where the smooth solution $v_\delta$ exists and $E(T) := \|e(\cdot,T)\|_{H^2(\R)} \le 1$, one has
\begin{equation}\label{eq:E-ode}
  \frac{dE}{dT} \le K_{S,M} E + \|R_\delta(\cdot,T)\|_{H^2(\R)}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $M>0$, and choose $S \ge \max(S_*, M, 1)$ as in~\eqref{eq:S-fix}. By Proposition~\ref{prop:stage1} and Proposition~\ref{prop:residual} (applied with $L=S$),
\begin{equation*}\begin{aligned}
\gamma_\delta := {}&e^{K_{S,M}(S+M)}\biggl(\|e(\cdot,-S)\|_{H^2(\R)}\\
 &+ (S+M)\sup_{-S\le T\le M}\|R_\delta(\cdot,T)\|_{H^2(\R)}\biggr)
\end{aligned}\end{equation*}
tends to $0$ as $\delta\downarrow 0$. Choose $\delta_1>0$ sufficiently small that for all $0<\delta<\delta_1$, Theorem~\ref{thm:entry} applies (giving smooth existence on $[-s_0,-S]$), Propositions~\ref{prop:exterior}, \ref{prop:residual}, and~\ref{prop:stage2-energy} hold on $[-S,M]$, and $\gamma_\delta < 1/2$.

For any $0<\delta<\delta_1$, let $T_* \in [-S,M]$ be the supremum of all $T_1\in[-S,M]$ such that the smooth solution $v_\delta$ exists on $[-S,T_1]$ and satisfies $E(T)\le 1$ throughout $[-S,T_1]$. Because $E(-S)\le \gamma_\delta < 1/2$ and $v_\delta$ is smooth at $T=-S$, continuity gives $T_* > -S$. On every compact subinterval $[-S,T_1]\subset[-S,T_*)$, Proposition~\ref{prop:stage2-energy} and Gronwall's inequality yield
\begin{equation}\label{eq:E-gronwall}
  \sup_{-S\le T\le T_1} E(T) \le \gamma_\delta < \frac{1}{2}.
\end{equation}
By one-dimensional Sobolev embedding $H^2(\R)\hookrightarrow W^{1,\infty}(\R)$ and~\eqref{eq:pdelta-unif}, at this fixed $\delta$ both $\|v_\delta\|_\infty \le \|p_\delta\|_\infty + C_1$ and $\|Dv_\delta\|_\infty \le \|Dp_\delta\|_\infty + C_1$ remain uniformly bounded on $[-S,T_*)$, which bounds $\|u\|_\infty + \|u_x\|_\infty$ uniformly on $[0, t_c + C\delta^2 T_*)$. By Lemma~\ref{lem:continuation}, the smooth solution cannot terminate at $t_c + C\delta^2 T_*$, so $v_\delta$ extends smoothly past $T_*$. If $T_* < M$, then continuity of $E$ together with $E(T_*)\le \gamma_\delta < 1/2 < 1$ would contradict maximality of $T_*$. Therefore $T_* = M$: the smooth solution exists on the entire physical interval $[0, t_c + C\epsilon^{4/7} M]$ (with $\epsilon_0 := \delta_1^{7/2}$), and~\eqref{eq:E-gronwall} yields the whole-line $H^2$ limit
\begin{equation}\label{eq:whole-line-H2}
  \lim_{\delta\downarrow 0}
  \sup_{-S\le T\le M} \|v_\delta(\cdot,T) - p_\delta(\cdot,T)\|_{H^2(\R)} = 0.
\end{equation}
Finally, on the target box $|X|,|T|\le M$ we have $p_\delta \equiv U$ since $R>M$. Applying the one-dimensional Sobolev embedding $\|f\|_{L^\infty(\R)} + \|Df\|_{L^\infty(\R)} \le C_{\mathrm{S}}\|f\|_{H^2(\R)}$ to~\eqref{eq:whole-line-H2} proves~\eqref{eq:main-limit} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Incoming Energy Uniqueness and Scope}\label{sec:uniqueness}

Our proof of Theorem~\ref{thm:main} yields two sharp structural consequences for the universal Painlev\'e~I hierarchy profile $U$ itself. First, combining the whole-line precritical entry theorem (Theorem~\ref{thm:entry}) with Stage~1 convergence (Proposition~\ref{prop:stage1}) transfers the full $H^3$ incoming decay rates to $U - H$ without invoking integrable KdV asymptotics.

\begin{corollary}[Sharp $H^3$ incoming decay of $U-H$]\label{cor:H3-incoming}
There exist constants $S_1\ge 1$ and $K>0$ such that for every $s\ge S_1$,
\begin{equation}\label{eq:U-H-H3}
  \|D^j(U - H)(\cdot,-s)\|_2 \le K s^{-9/4 - 3j/2},
  \qquad 0\le j\le 3.
\end{equation}
In particular, by one-dimensional interpolation and~\eqref{eq:DH-lower},
\begin{equation}\label{eq:DU-lower}
  DU(X,-s) \ge -\frac{1}{s} - K_1 s^{-9/2},
  \qquad X\in\R, \quad s\ge S_1.
\end{equation}
\end{corollary}

\begin{proof}
Pick any single datum satisfying~\eqref{eq:cusp-hyp}, for instance the concrete KdV choice $a(u)=6u$, $b=1$, $d=0$, and $\phi(x)=-\sech^2 x$. Writing $z=\tanh x\in(-1,1)$, one has $h(x) = 6\phi'(x) = 12z(1-z^2)$, whose derivative $h'(x)=12(1-3z^2)(1-z^2)$ vanishes at $z=\pm 1/\sqrt{3}$; the unique negative global minimum occurs at $z=-1/\sqrt{3}$ with $h(\xi_c)=-8/\sqrt{3}<0$ and $h''(\xi_c)=32/\sqrt{3}>0$.

Apply Theorem~\ref{thm:entry} to this single datum to obtain fixed constants $S_1 := S_*\ge 1$ and $K>0$, independent of $\delta$ and $s$, such that $\|D^j(v_\delta - Q_\delta)(\cdot,-s)\|_2 \le K s^{-9/4-3j/2}$ for $0\le j\le 3$ and $S_1\le s\le s_0$. For any fixed $s\ge S_1$, apply Proposition~\ref{prop:stage1} with $M=1$ and $S = s$ (if $s\ge \max(S_1,1)$) to get $\|(v_\delta - p_\delta)(\cdot,-s)\|_{H^2(\R)}\to 0$ as $\delta\downarrow 0$. Since $(p_\delta - Q_\delta)(\cdot,-s) = (U-H)(\cdot,-s) + (1-\eta)(H-Q_\delta)(\cdot,-s)$ and the compactly supported term tends to $0$ in $H^3(\R)$ by Proposition~\ref{prop:exterior}, we obtain
\begin{equation*}
  (v_\delta - Q_\delta)(\cdot,-s) \longrightarrow (U-H)(\cdot,-s)
  \quad\text{strongly in } H^2(\R).
\end{equation*}
Passing to the limit $\delta\downarrow 0$ immediately gives~\eqref{eq:U-H-H3} for $j=0,1,2$. For $j=3$, the uniform bound $\|D^3(v_\delta - Q_\delta)(\cdot,-s)\|_2 \le K s^{-27/4}$ implies weak compactness in $L^2(\R)$; the strong $H^2$ limit identifies the weak limit as $D^3(U-H)(\cdot,-s)$, and weak lower semicontinuity of the $L^2$ norm yields~\eqref{eq:U-H-H3} for $j=3$. Finally, the elementary interpolation $\|Df\|_\infty \le \sqrt{2}\|Df\|_2^{1/2}\|D^2 f\|_2^{1/2}$ (Appendix~\ref{app:continuation}) gives $\|D(U-H)(\cdot,-s)\|_\infty \le \sqrt{2} K s^{-9/2}$, which combined with~\eqref{eq:DH-lower} yields~\eqref{eq:DU-lower}.
\end{proof}

\begin{remark}\label{rem:CG-calibration}
In the benchmark KdV case $a(u)=6u$, $b=1$, $d=0$, $\phi(x)=-\sech^2 x$, the datum satisfies~\cite[Assumptions~1.1]{ClaeysGrava2008}, with $k=-f_-'''(u_c)$, $A=(2/k^2)^{1/7}$, $B=(8k)^{1/7}$, and $C=(4k^3)^{1/7}/6$, so~\cite[Theorem~1.2, Eqs.~(1.14)--(1.15)]{ClaeysGrava2008} gives pointwise convergence $v_\delta(X,-s)\to U(X,-s)$ at fixed $s$. One could alternatively use that single calibration datum with Fatou's lemma and weak $H^3$ compactness to obtain~\eqref{eq:U-H-H3} directly from Theorem~\ref{thm:entry} before Stage~1, bypassing~\cite[Theorem~1.2]{Claeys2010}. By instead using the direct incoming proof of Proposition~\ref{prop:incoming}, Theorem~\ref{thm:main} stands completely independent of inverse-scattering asymptotics for the KdV Cauchy problem.
\end{remark}

With the sharp lower bound~\eqref{eq:DU-lower} in hand, we deduce a dynamical uniqueness theorem that selects $U$ purely through its incoming $L^2$ energy behavior, without assuming any uniqueness conjecture for the fourth-order ordinary differential equation~\eqref{eq:string}.

\begin{theorem}[Uniqueness from incoming energy data]\label{thm:uniqueness}
Let $T_1\in\R$, and let $Y\in C^\infty(\R\times(-\infty,T_1];\R)$ be any smooth solution of the KdV equation $Y_T + Y DY + \frac{1}{12}D^3 Y = 0$ on $\R\times(-\infty,T_1]$ such that:
\begin{enumerate}
  \item $Y - U \in C([a_0,b_0];H^3(\R)) \cap C^1([a_0,b_0];L^2(\R))$ on every compact interval $[a_0,b_0]\subset(-\infty,T_1]$;
  \item $\lim_{s\to\infty} s^{1/2}\|(Y-H)(\cdot,-s)\|_2 = 0$.
\end{enumerate}
Then $Y(X,T) = U(X,T)$ for all $(X,T)\in\R\times(-\infty,T_1]$.
\end{theorem}

Note that hypothesis~(1) holds automatically whenever $Y-H$ obeys the tail bounds~\eqref{eq:tail-derivs} through order $j=3$ uniformly on compact time intervals (by~\eqref{eq:Z0t-exact} with $Y$ in place of $U$).

\begin{proof}
Set $w := Y - U$. Subtracting~\eqref{eq:U-kdv} from the KdV equation for $Y$ gives
\begin{equation}\label{eq:uniq-pde}
  w_T + D\!\left(Uw + \frac{1}{2}w^2\right) + \frac{1}{12}D^3 w = 0.
\end{equation}
Because the background speed $U$ grows like $|X|^{1/3}$ at spatial infinity, we justify the $L^2$ energy identity on any compact interval $[T_a,T_b]\subset(-\infty,T_1]$ by inserting a smooth spatial cutoff $\chi_N(X) = \chi(X/N)$ equal to $1$ for $|X|\le N$ and $0$ for $|X|\ge 2N$, and sending $N\to\infty$ (see Appendix~\ref{app:H2}, Lemma~\ref{lem:cutoff-energy}). This yields
\begin{equation}\label{eq:uniq-energy}
  \frac{1}{2}\frac{d}{dT}\|w\|_2^2
  = -\frac{1}{2}\int_{\R} DU\, w^2\,dX.
\end{equation}
Choose $S \ge \max(S_1, -T_1 + 1)$, where $S_1$ is given by Corollary~\ref{cor:H3-incoming}. On $[-L,-S]$ ($L>S$), substituting~\eqref{eq:DU-lower} into~\eqref{eq:uniq-energy} gives
\begin{equation*}
  \frac{d}{dT}\|w\|_2
  \le \left(\frac{1}{2(-T)} + \frac{K_1}{2}(-T)^{-9/2}\right)\|w\|_2,
\end{equation*}
which integrates to
\begin{equation}\label{eq:uniq-transfer}
  \|w(\cdot,-S)\|_2
  \le e^{(K_1/7)S^{-7/2}}\!\left(\frac{L}{S}\right)^{1/2}
      \|w(\cdot,-L)\|_2.
\end{equation}
By the triangle inequality,
\begin{equation*}\begin{aligned}
L^{1/2}\|w(\cdot,-L)\|_2 &\le L^{1/2}\|(Y-H)(\cdot,-L)\|_2\\
 &+L^{1/2}\|(U-H)(\cdot,-L)\|_2,
\end{aligned}\end{equation*}
which tends to $0$ as $L\to\infty$ by hypothesis~(2) and Proposition~\ref{prop:incoming}. Hence $w(\cdot,-S)\equiv 0$. Finally, on the compact interval $[-S,T_1]$, $\|DU\|_{L^\infty(\R\times[-S,T_1])}<\infty$ by smoothness of $U$,~\eqref{eq:exterior-bds}, and~\eqref{eq:tail-derivs}. Applying Gronwall's inequality to~\eqref{eq:uniq-energy} on $[-S,T_1]$ yields $w\equiv 0$ on $[-S,T_1]$; since $S$ can be taken arbitrarily large, $Y\equiv U$ on $\R\times(-\infty,T_1]$.
\end{proof}

We conclude by summarizing the physical scope and reusable components of our analysis. Three ingredients cleanly decouple: (i) the whole-line precritical entry theorem (Theorem~\ref{thm:entry}), which upgrades fixed-time semiclassical approximation~\cite{MasoeroRaimondo2011} into the shrinking cusp regime for arbitrary smooth speeds and constant odd dispersions of either sign; (ii) the direct incoming energy selection of $U$ (Propositions~\ref{prop:tails}--\ref{prop:incoming}, Corollary~\ref{cor:H3-incoming}, and Theorem~\ref{thm:uniqueness}), which isolates the universal four-ray branch dynamically; and (iii) the exterior transport-cancelling gluing and two-stage stability scheme (Propositions~\ref{prop:exterior}--\ref{prop:stage2-energy}), which transfers any smooth KdV profile satisfying~\eqref{eq:incoming-weak} and~\eqref{eq:tail-derivs} into a whole-line $H^2$ approximation across the fold.

At the same time, the proof makes clear where its boundaries lie. The constant-coefficient skew-symmetry of $P_\delta$ is essential for cancelling high-frequency dispersive fluxes across all wavenumbers; extending these estimates to variable-coefficient or nonlinear higher-order Hamiltonian perturbations---the full scope of Dubrovin's conjecture~\cite{Dubrovin2005}---or proving uniformity in $d$ as $|d|\to\infty$ remains open. Likewise, understanding how universal initial breakup connects to later large-time dispersive shock formation, Kawahara non-convex radiation~\cite{SprengerHoefer2016}, or possible supercritical blow-up~\cite{KleinPeter2013} on longer $O(1)$ time scales is a compelling direction for future work.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://doi.org/10.5281/zenodo.25863520}{full source archive} is available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\onecolumngrid
\appendix

\section{Local Well-Posedness, Continuation Criterion, and Interpolation}\label{app:continuation}

In this appendix we prove Lemma~\ref{lem:continuation} and record the elementary one-dimensional interpolation inequalities used throughout the paper.

\begin{lemma}[One-dimensional interpolation inequalities]\label{lem:1D-interp}
For every $f\in H^1(\R)$,
\begin{equation}\label{eq:agmon}
  \|f\|_\infty \le \sqrt{2}\,\|f\|_2^{1/2}\|f'\|_2^{1/2}.
\end{equation}
For every $f\in H^3(\R)$,
\begin{equation}\label{eq:H2-H3-interp}
  \|f\|_{H^2(\R)} \le \|f\|_2^{1/3}\|f\|_{H^3(\R)}^{2/3},
\end{equation}
where $\|f\|_{H^k(\R)} := \big(\int_{\R}(1+\xi^2)^k|\widehat{f}(\xi)|^2\,\frac{d\xi}{2\pi}\big)^{1/2}$ (equivalent to $\big(\sum_{j=0}^k\|D^j f\|_2^2\big)^{1/2}$ up to a fixed numerical factor). Moreover, for every integer $L\ge 1$ and $1\le l\le L$, there exists $C_{L,l}>0$ such that for all $w\in H^L(\R)\cap L^\infty(\R)$,
\begin{equation}\label{eq:GN-1D}
  \|\partial_x^l w\|_{L^{2L/l}(\R)}
  \le C_{L,l}\,\|w\|_\infty^{1-l/L}\|\partial_x^L w\|_2^{l/L}.
\end{equation}
\end{lemma}

\begin{proof}
For $f\in\mathcal{S}(\R)$, $f(x)^2 = 2\int_{-\infty}^x f(y)f'(y)\,dy \le 2\|f\|_2\|f'\|_2$, giving~\eqref{eq:agmon} by density. For~\eqref{eq:H2-H3-interp}, H\"older's inequality with exponents $(3,3/2)$ applied to $(1+\xi^2)^2|\widehat{f}|^2 = (|\widehat{f}|^2)^{1/3}[(1+\xi^2)^3|\widehat{f}|^2]^{2/3}$ yields~\eqref{eq:H2-H3-interp} directly. Finally,~\eqref{eq:GN-1D} is the classical one-dimensional Gagliardo--Nirenberg inequality: for $L=1$, $l=1$ it is tautological, and for $L\ge 2$ it follows inductively from the elementary integration-by-parts identity
\begin{equation*}
  \int_{\R} |\partial_x g|^{2p}\,dx
  = -(2p-1)\int_{\R} g\,|\partial_x g|^{2p-2}\,\partial_x^2 g\,dx
\end{equation*}
(valid for $p\ge 1$ and $g\in\mathcal{S}(\R)$), which via H\"older's inequality yields $\|\partial_x g\|_{2p}^2 \le (2p-1)\|g\|_{q}\|\partial_x^2 g\|_r$ whenever $1/q + 1/r = 1/p$. Chaining these three-term inequalities over $l=1,\dots,L-1$ gives~\eqref{eq:GN-1D}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:continuation}]
Fix $\epsilon>0$ and let $m\ge 5$ be any integer. By Masoero and Raimondo~\cite[Section~3, Eq.~(9), Theorem~6]{MasoeroRaimondo2011} applied with $n=2$, speed $-a$, and constant odd-derivative coefficients $-b\epsilon^2$ and $-d\epsilon^4$, for every initial datum $\psi\in H^m(\R)$ there exists a local existence time $T_{\mathrm{loc}}(\|\psi\|_{H^m})>0$ (nonincreasing in $\|\psi\|_{H^m}$) and a unique solution $u\in C([0,T_{\mathrm{loc}}];H^m(\R))$ of~\eqref{eq:pde}. Since $\phi\in\mathcal{S}(\R)\subset\bigcap_{m\ge 5} H^m(\R)$, let $[0,t_{\max}^{(m)})$ denote the maximal existence interval in $H^m(\R)$, so $t_{\max}^{(m+1)}\le t_{\max}^{(m)}$.

Suppose $t_1\in(0,t_{\max}^{(5)}]$ is finite and $\Lambda := \sup_{0\le t<t_1}(\|u(t)\|_\infty + \|u_x(t)\|_\infty) < \infty$. We show that for every integer $m\ge 5$, $\|u(t)\|_{H^m}$ remains uniformly bounded on $[0,t_1)\cap[0,t_{\max}^{(m)})$, which by the local existence theorem implies both $t_{\max}^{(m)} = t_{\max}^{(5)}$ for all $m\ge 5$ and $t_{\max}^{(5)}>t_1$.

First, for $m=0$, let $\mathcal{A}(z) := \int_0^z r a(r)\,dr$. Multiplying~\eqref{eq:pde} by $u$ and integrating over $\R$ (justified for $u\in C_t H^5$) makes $\int \partial_x\mathcal{A}(u)\,dx = 0$ and eliminates both odd derivatives, so $\|u(t)\|_2 = \|\phi\|_2$ is conserved.

Next, fix any $m\ge 5$ and a subinterval $[0,t_2]\subset[0,t_1)\cap[0,t_{\max}^{(m)})$. To justify differentiating the energy identity without assuming $u\in H^{m+5}$, let $J_\rho$ ($\rho>0$) be a standard symmetric Friedrichs spatial mollifier (convolution with $\rho^{-1}\chi(\cdot/\rho)$, where $\chi\in C_c^\infty(\R)$ is even, nonnegative, and has unit integral). Applying $J_\rho\partial_x^m$ to~\eqref{eq:pde} and pairing in $L^2(\R)$ with $u_\rho^{(m)} := J_\rho\partial_x^m u$ gives
\begin{equation}\label{eq:moll-energy}
  \frac{1}{2}\frac{d}{dt}\|u_\rho^{(m)}\|_2^2
  + \langle u_\rho^{(m)}, J_\rho\partial_x^m(a(u)u_x)\rangle = 0,
\end{equation}
because $J_\rho$ commutes with $\partial_x^3$ and $\partial_x^5$, which are skew-symmetric on $H^\infty(\R)$. Split
\begin{equation}\label{eq:comm-split}
\begin{split}
  J_\rho\partial_x^m(a(u)u_x)
  &= a(u)\partial_x u_\rho^{(m)}
     + [J_\rho, a(u)]\partial_x^{m+1} u \\
  &\quad + J_\rho\big([\partial_x^m, a(u)] u_x\big).
\end{split}
\end{equation}
For the first term, integration by parts gives
\begin{equation*}
  \big|\langle u_\rho^{(m)}, a(u)\partial_x u_\rho^{(m)}\rangle\big|
  = \frac{1}{2}\left|\int_{\R} (a(u))_x |u_\rho^{(m)}|^2\,dx\right|
  \le C(\Lambda)\|u_\rho^{(m)}\|_2^2.
\end{equation*}
For the second term, the classical Friedrichs commutator lemma (since $a(u)_x\in L^\infty$ and $\partial_x^m u\in L^2$) yields
\begin{equation*}
  \|[J_\rho, a(u)]\partial_x^{m+1} u\|_2 \longrightarrow 0
  \qquad (\rho\downarrow 0)
\end{equation*}
for each $t$, dominated uniformly on $[0,t_2]$ by $C\|a(u)_x\|_\infty\|\partial_x^m u\|_2$.

For the third term, expand the commutator by Leibniz's and Fa\`a di Bruno's rules:
\begin{equation*}
  [\partial_x^m, a(u)]u_x
  = \sum_{j=1}^m \binom{m}{j}\partial_x^j(a(u))\,\partial_x^{m+1-j}u
\end{equation*}
is a finite linear combination of products
\begin{equation*}
  a^{(r)}(u)\prod_{i=1}^{r+1} \partial_x^{l_i} w,
  \qquad w := u_x,
\end{equation*}
where $1\le r\le m$, each $l_i\ge 0$, and $L := \sum_{i=1}^{r+1} l_i = m - r \le m-1$. Notice that $\|a^{(r)}(u)\|_\infty \le C_{m,\Lambda}$. If $L=0$ (i.e., $r=m$), then the product is $a^{(m)}(u)w^{m+1}$, whose $L^2$ norm is bounded by $C_{m,\Lambda}\|w\|_\infty^m\|w\|_2 \le C_{m,\Lambda}\|u\|_{H^m}$. If $L\ge 1$, then for every index $i$ with $l_i\ge 1$, Lemma~\ref{lem:1D-interp} (\eqref{eq:GN-1D}) gives
\begin{equation*}
  \|\partial_x^{l_i} w\|_{L^{2L/l_i}}
  \le C_{L,l_i}\|w\|_\infty^{1-l_i/L}\|\partial_x^L w\|_2^{l_i/L}.
\end{equation*}
Since $\sum_{l_i\ge 1} l_i/(2L) = 1/2$ and indices with $l_i=0$ are bounded by $\|w\|_\infty\le\Lambda$, H\"older's inequality yields
\begin{equation*}
  \left\|a^{(r)}(u)\prod_{i=1}^{r+1}\partial_x^{l_i} w\right\|_2
  \le C_{m,\Lambda}\|\partial_x^{L+1} u\|_2
  \le C_{m,\Lambda}\|u\|_{H^m},
\end{equation*}
because $L+1 = m - r + 1 \le m$. Since $\|J_\rho\|_{L^2\to L^2}\le 1$, we obtain $\|J_\rho([\partial_x^m,a(u)]u_x)\|_2 \le C_{m,\Lambda}\|u\|_{H^m}$.

Integrating~\eqref{eq:moll-energy} over $[0,t]\subset[0,t_2]$, sending $\rho\downarrow 0$ by dominated convergence, and summing over $0\le k\le m$ yields
\begin{equation*}
  \|u(t)\|_{H^m}^2
  \le \|\phi\|_{H^m}^2 + C_{m,\Lambda}\int_0^t \|u(\tau)\|_{H^m}^2\,d\tau.
\end{equation*}
Gronwall's inequality therefore gives
\begin{equation}\label{eq:Hm-apriori}
  \|u(t)\|_{H^m} \le e^{C_{m,\Lambda}t_1}\|\phi\|_{H^m}
\end{equation}
on $[0,t_1)\cap[0,t_{\max}^{(m)})$. Applying~\eqref{eq:Hm-apriori} at $m=5$ bounds $\|u(t)\|_{H^5}$ uniformly on $[0,t_1)$; restarting the local well-posedness theorem~\cite[Theorem~6]{MasoeroRaimondo2011} from $t_1-\eta$ with $\eta < \frac{1}{2}T_{\mathrm{loc}}(e^{C_{5,\Lambda}t_1}\|\phi\|_{H^5})$ extends the $H^5$ solution strictly past $t_1$, so $t_{\max}^{(5)}>t_1$. Moreover, on any compact $[0,t_2]\subset[0,t_{\max}^{(5)})$, Sobolev embedding $H^5(\R)\hookrightarrow W^{1,\infty}(\R)$ provides a finite $\Lambda(t_2)$, so~\eqref{eq:Hm-apriori} rules out blow-up in $H^m(\R)$ for every $m\ge 5$, giving $t_{\max}^{(m)} = t_{\max}^{(5)} =: t_{\max}(\epsilon)$ and smooth regularity by the PDE~\eqref{eq:pde}.
\end{proof}

\section{Characteristic Geometry of the Dispersionless Solution}\label{app:geometry}

Here we prove Propositions~\ref{prop:precrit-Q} and~\ref{prop:exterior}. Recall $q=a\circ\phi$, $h=q'$, $F_t(\xi)=\xi+tq(\xi)$, and $J_t(\xi)=1+th(\xi)$.

\begin{proof}[Proof of Proposition~\ref{prop:precrit-Q}]
For $T=-s\in[-s_0,0)$, we have $t = t_c - C\delta^2 s \in [0,t_c)$, so $J_t(\xi) = 1+th(\xi) \ge 1 - t/t_c = C\delta^2 s/t_c > 0$. Differentiating $W_\delta(X,T) = [q(\xi)-a_c]/(a'_c A\delta)$ with respect to $X$ using $\partial_X = B\delta^3 J_t^{-1}\partial_\xi$ and $B/(a'_c A) = C$ gives
\begin{equation*}
  DW_\delta(X,-s) = C\delta^2\frac{h(\xi)}{1+th(\xi)}.
\end{equation*}
For $t\ge 0$, the function $r\mapsto r/(1+tr)$ is strictly increasing on $(-1/t,\infty)$ (its derivative is $(1+tr)^{-2}>0$; at $t=0$ it is the identity). Evaluating at the global minimum $h(\xi)\ge h(\xi_c)=-1/t_c$ gives
\begin{equation*}
  DW_\delta(X,-s)
  \ge C\delta^2\frac{-1/t_c}{1-t/t_c}
  = C\delta^2\frac{-1/t_c}{C\delta^2 s/t_c}
  = -\frac{1}{s},
\end{equation*}
which proves~\eqref{eq:DW-lower}.

To prove~\eqref{eq:Q-precrit-bds}, let $y := \xi - \xi_c$, $\tau := t_c - t = C\delta^2 s \in [C\delta^2, t_c]$, and $\rho := (\tau + y^2)^{1/2}$. By~\eqref{eq:cusp-hyp}, $h'(\xi_c)=0$ and $h''(\xi_c)>0$, so there exists a fixed $\eta_0>0$ such that
\begin{equation*}
  c_1 y^2 \le h(\xi_c+y) - h(\xi_c) \le c_2 y^2
  \qquad (|y|\le\eta_0)
\end{equation*}
for constants $0<c_1\le c_2$. We treat $|y|\le\eta_0$ and $|y|>\eta_0$ separately.

\emph{Near region $|y|\le\eta_0$.}---Write
\begin{equation*}
  J_t(\xi) = \frac{\tau}{t_c} + t\big(h(\xi) - h(\xi_c)\big).
\end{equation*}
When $t\ge t_c/2$, we immediately have $J_t(\xi) \asymp \tau + y^2 = \rho^2$. When $0\le t\le t_c/2$, we have $\tau\in[t_c/2,t_c]$, so $\rho^2 \asymp 1$ on $|y|\le\eta_0$ while $1/2 \le J_t(\xi) \le 1 + t_c c_2\eta_0^2$; thus $J_t(\xi)\asymp\rho^2$ holds throughout $t\in[0,t_c)$ and $|y|\le\eta_0$.

For derivatives of $J_t$ on $|y|\le\eta_0$: $|\partial_\xi J_t| = t|h'(\xi)|\le K_1|y|\le K_1\rho$, and for $l\ge 2$, $|\partial_\xi^l J_t| = t|h^{(l)}(\xi)|\le K_l \le K'_l \rho^{2-l}$ because $\rho \le (t_c+\eta_0^2)^{1/2}$ is bounded. By induction on $l$ via Leibniz's rule applied to $J_t\cdot J_t^{-1}=1$,
\begin{equation}\label{eq:Jinv-derivs}
  |\partial_\xi^l(J_t^{-1})| \le K_l \rho^{-2-l},
  \qquad l\ge 0,\quad |y|\le\eta_0.
\end{equation}
Similarly, let $g_1(\xi)$ stand for either $\phi(\xi)-u_c$ or $q(\xi)-a_c$. Then $|g_1(\xi)|\le K_0|y|\le K_0\rho$ and $|\partial_\xi^l g_1(\xi)|\le K_l \rho^{1-l}$ for all $l\ge 1$ on $|y|\le\eta_0$. By induction on $m\ge 0$, define $f_m := (J_t^{-1}\partial_\xi)^m g_1$; if $|\partial_\xi^l f_m|\le K_{m,l}\rho^{1-3m-l}$ for all $l\ge 0$, then Leibniz's rule and~\eqref{eq:Jinv-derivs} give
\begin{equation*}
  |\partial_\xi^l(J_t^{-1}\partial_\xi f_m)|
  \le \sum_{r=0}^l \binom{l}{r} K_r\rho^{-2-r}\,K_{m,l-r+1}\rho^{-3m-l+r}
  \le K_{m+1,l}\rho^{1-3(m+1)-l}.
\end{equation*}
Since $D^m Q_\delta = A^{-1}B^m\delta^{3m-1} f_m$ (for $g_1=\phi-u_c$) and $D^m W_\delta = (a'_c A)^{-1}B^m\delta^{3m-1} f_m$ (for $g_1=q-a_c$), it follows for every $m\ge 1$ and $|y|\le\eta_0$ that
\begin{equation}\label{eq:near-ptwise}
  |D^m Q_\delta| + |D^m W_\delta|
  \le K_m \delta^{3m-1} \rho^{1-3m}.
\end{equation}
Since $\rho \ge \tau^{1/2} = (C\delta^2 s)^{1/2}$ and $1-3m<0$, Eq.~\eqref{eq:near-ptwise} yields
\begin{equation*}
  |D^m Q_\delta| + |D^m W_\delta|
  \le K_m \delta^{3m-1}(C^{1/2}\delta s^{1/2})^{1-3m}
  = K'_m s^{(1-3m)/2}.
\end{equation*}
For the $L^2_X$ norm over the image of $|y|\le\eta_0$, change variables $dX = J_t(\xi)\,d\xi/(B\delta^3) \le K\delta^{-3}\rho^2\,dy$:
\begin{equation*}
\begin{split}
  \int_{|y|\le\eta_0} \big(|D^m Q_\delta|^2 + |D^m W_\delta|^2\big)
  &\frac{J_t}{B\delta^3}\,dy \\
  &\le K_m \delta^{6m-5}\int_{\R}(\tau + y^2)^{2-3m}\,dy \\
  &= K'_m \delta^{6m-5}\tau^{5/2-3m}
   = K''_m s^{5/2-3m},
\end{split}
\end{equation*}
where we substituted $y=\tau^{1/2}z$ (convergent since $6m-4\ge 2>1$ for $m\ge 1$) and $\tau=C\delta^2 s$.

\emph{Far region $|y|>\eta_0$.}---By uniqueness of the negative global minimum in~\eqref{eq:cusp-hyp} and $h(\xi)\to 0$ as $|\xi|\to\infty$, there exists $c_0\in(0,1)$ such that $h(\xi) \ge -(1-c_0)/t_c$ for all $|y|>\eta_0$. Hence $J_t(\xi) \ge c_0 > 0$ uniformly for all $t\in[0,t_c]$ and $|y|>\eta_0$. Since $\phi, q\in\mathcal{S}(\R)$ up to the additive constant $a(0)$ in $q$, every derivative $\partial_\xi^l J_t$, $\partial_\xi^l\phi$, and $\partial_\xi^l q$ ($l\ge 1$) decays faster than any power of $\japair{y}$. Consequently, for every $m\ge 1$ and $N\ge 1$,
\begin{equation}\label{eq:far-ptwise}
  |D^m Q_\delta| + |D^m W_\delta|
  \le K_{m,N}\delta^{3m-1}\japair{y}^{-N}
  \qquad (|y|>\eta_0).
\end{equation}
Because $s\le s_0 = t_c/(C\delta^2)$ implies $\delta \le (t_c/C)^{1/2}s^{-1/2}$, taking $N=0$ in~\eqref{eq:far-ptwise} gives $|D^m Q_\delta|+|D^m W_\delta|\le K_m\delta^{3m-1}\le K'_m s^{(1-3m)/2}$. Taking $N=1$ and integrating against $J_t\,dy/(B\delta^3)$ adds at most $K_m\delta^{6m-5} \le K'_m s^{5/2-3m}$ (using $6m-5\ge 1$) to the squared $L^2_X$ norm. Combining both regions and taking square roots proves~\eqref{eq:Q-precrit-bds}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:exterior}]
Fix $M>0$ and $L\ge 1$. For $T\in[-L,M]$, take $\delta\le\delta_0(L,M)$ small enough that $t = t_c + C\delta^2 T \in [t_c/2, 2t_c]$. Expanding $q(\xi_c+y) - a_c = -y/t_c + h''(\xi_c)y^3/6 + O(y^4)$ gives
\begin{equation}\label{eq:X-taylor}
\begin{split}
  B\delta^3 X
  &= y + t\big(q(\xi_c+y) - a_c\big) \\
  &= -\frac{C\delta^2 T}{t_c}y
     + \frac{t h''(\xi_c)}{6}y^3 + O(y^4), \\
  J_t(\xi_c+y)
  &= -\frac{C\delta^2 T}{t_c}
     + \frac{t h''(\xi_c)}{2}y^2 + O(y^3).
\end{split}
\end{equation}
Choose $\eta_1\in(0,\eta_0]$ small enough (independent of $L,M,\delta$) that on $|y|\le\eta_1$ and $t\in[t_c/2,2t_c]$, the $O(y^4)$ remainder in $B\delta^3 X$ is at most $\frac{1}{12}t h''(\xi_c)|y|^3$ and the $O(y^3)$ remainder in $J_t$ is at most $\frac{1}{4}t h''(\xi_c)y^2$.

\emph{Single-valuedness for $|X|\ge R_0(M)$.}---For $T\in[-L,0)$, $F_t$ is already globally invertible. For $T\in[0,M]$, pick $K_1 = K_1(M)>0$ large enough that $\frac{1}{12}t_c h''(\xi_c)K_1^2 \ge 2CM/t_c$. Then for $K_1\delta \le |y|\le \eta_1$ (requiring $\delta$ small so $K_1\delta<\eta_1$), Eq.~\eqref{eq:X-taylor} gives
\begin{equation}\label{eq:posT-comp}
  J_t(\xi_c+y) \asymp y^2 > 0, \qquad
  \sgn(B\delta^3 X) = \sgn(y), \qquad
  |B\delta^3 X| \asymp |y|^3,
\end{equation}
uniformly for $T\in[0,M]$. Meanwhile, on $|y|\le K_1\delta$,~\eqref{eq:X-taylor} implies $|X|\le K_2(M)$. On $|y|>\eta_1$, we have $J_{t_c}(\xi)\ge c_1>0$ uniformly, so for $|t-t_c|=C\delta^2|T|\le c_1/(2\|h\|_\infty)$ (enforced by $\delta\le\delta_0(L,M)$), $J_t(\xi)\ge c_1/2>0$ holds throughout $|y|>\eta_1$. Moreover, $F_{t_c}(\xi_c+y)-(\xi_c+a_c t_c)$ is strictly increasing on $|y|\ge\eta_1$ with magnitude at least $c_2\eta_1^3$ and sign matching $\sgn(y)$, while the perturbation $(t-t_c)(q(\xi)-a_c)=O(\delta^2|T|)$ is smaller than $\frac{1}{2}c_2\eta_1^3$ for $\delta\le\delta_0(L,M)$. Hence $F_t(\xi_c+y)-(\xi_c+a_c t)$ maps $[K_1\delta,\infty)$ strictly increasingly onto $[B\delta^3 X_+(T),\infty)$ and $(-\infty,-K_1\delta]$ strictly increasingly onto $(-\infty, B\delta^3 X_-(T)]$, with $|X_\pm(T)|\le K_2(M)$. Choosing
\begin{equation*}
  R_0(M) := \max\!\left(1, R_{\mathrm{ext}}(M), K_2(M)+1, \frac{2\sqrt{2}}{3}M^{3/2}+1\right)
\end{equation*}
guarantees that every $(X,T)\in\{|X|\ge R_0(M)\}\times[-L,M]$ has a unique preimage $\xi(X,T)$ with $J_t(\xi)>0$, proving item~(1).

\emph{Algebraic exterior bounds~\eqref{eq:exterior-bds}.}---Let $|X|\ge R_0(M)$ and $T\in[-L,M]$.
\begin{itemize}
  \item \emph{Case $0\le T\le M$ and $K_1\delta\le|y|\le\eta_1$:} By~\eqref{eq:posT-comp}, $|y|\asymp \delta|X|^{1/3}$, so $|Q_\delta|+|W_\delta|\lesssim |y|/\delta \lesssim |X|^{1/3}$. Since $J_t\asymp y^2$ and $|\partial_\xi^l J_t|\le K_l|y|^{2-l}$ ($l\ge 1$), the same reciprocal induction as in Proposition~\ref{prop:precrit-Q} (with $\rho$ replaced by $|y|$) yields for $m\ge 1$:
  \begin{equation*}
    |D^m Q_\delta| + |D^m W_\delta|
    \le K_m \delta^{3m-1}|y|^{1-3m}
    \le K'_m |X|^{1/3-m}.
  \end{equation*}
  \item \emph{Case $-L\le T\le 0$ and $|y|\le\eta_1$:} Here $\tau = C\delta^2|T|\ge 0$ and both leading terms in~\eqref{eq:X-taylor} have the sign of $y$, so $J_t\asymp \rho^2 = \tau + y^2$ and $|B\delta^3 X|\asymp |y|(\tau+y^2) = |y|\rho^2$. Because $|y|\le\rho$, this implies both $|y|^3\lesssim \delta^3|X|$ (hence $|Q_\delta|+|W_\delta|\lesssim |y|/\delta\lesssim |X|^{1/3}$) and $\delta^3|X|\lesssim \rho^3$ (hence $\rho\gtrsim \delta|X|^{1/3}$). Plugging $\rho\gtrsim \delta|X|^{1/3}$ into~\eqref{eq:near-ptwise} gives $|D^m Q_\delta|+|D^m W_\delta|\le K_m\delta^{3m-1}\rho^{1-3m}\le K'_m|X|^{1/3-m}$ for all $m\ge 1$.
  \item \emph{Case $|y|>\eta_1$:} Because $q$ is bounded, $J_{t_c}>0$ on $|y|>0$, and $|t-t_c|=O_L(\delta^2)$ is small, $|B\delta^3 X| = |y + t(q(\xi_c+y)-a_c)| \asymp |y|\ge\eta_1$. In particular $\delta^{-3}\lesssim |X|/\eta_1$, so $\delta^{-1}\lesssim |X|^{1/3}$. Thus $|Q_\delta|+|W_\delta|\lesssim \delta^{-1}\lesssim |X|^{1/3}$. For $m\ge 1$, taking $N=m$ in~\eqref{eq:far-ptwise} gives
  \begin{equation*}
    |D^m Q_\delta| + |D^m W_\delta|
    \le K_m \delta^{3m-1}|y|^{-m}
    \asymp \delta^{-1}|X|^{-m}
    \lesssim |X|^{1/3-m}.
  \end{equation*}
\end{itemize}
Since $|X|\asymp\japair{X}$ on $|X|\ge R_0(M)\ge 1$, this proves~\eqref{eq:exterior-bds}.

\emph{Compact smooth convergence $Q_\delta\to H$.}---Let $\mathcal{K}$ be any compact subset of $(\R\times[-L,0))\cup(\{|X|\ge R_0(M)\}\times[-L,M])$. Because $|X|\gtrsim\delta^{-3}$ whenever $|y|>\eta_1$, for sufficiently small $\delta$ every $(X,T)\in\mathcal{K}$ has $|y|\le\eta_1$. Moreover, the comparisons $|B\delta^3 X|\asymp |y|(\tau+y^2)$ (for $T\le 0$) and $|B\delta^3 X|\asymp |y|^3$ (for $T\ge 0$, $|y|\ge K_1\delta$) force $|y|=O_{\mathcal{K}}(\delta)$ uniformly on $\mathcal{K}$. Thus $u^0 = u_c + A\delta Q_\delta$ lies in the domain of the local inverse $f$, and $Q_\delta$ stays uniformly bounded on $\mathcal{K}$.

Substituting $x = f(u^0) + t a(u^0) = g(u^0) + (t-t_c)a(u^0)$ and $x_c + a_c(t-t_c) = g(u_c) + (t-t_c)a_c$ into~\eqref{eq:coords} gives the exact identity
\begin{equation}\label{eq:Phi-delta}
  X = \Phi_\delta(Q_\delta,T)
  := \frac{g(u_c+A\delta Q_\delta)-g(u_c)}{B\delta^3}
     + T V_\delta(Q_\delta).
\end{equation}
By~\eqref{eq:g-derivs},~\eqref{eq:k-formula}, and $kA^3=B$, Taylor's theorem with integral remainder shows that $\Phi_\delta(q,T) = Tq - q^3/6 + \delta\Psi(q,T,\delta)$, where $\Psi$ is smooth on bounded $(q,T)$ sets near $\delta=0$. On $\mathcal{K}$, the cubic equation $\Phi_0(q,T) = Tq - q^3/6 = X$ has the unique real root $q = H(X,T)$, and $\partial_q\Phi_0(H,T) = T - H^2/2 \neq 0$. Because $Q_\delta$ is bounded on $\mathcal{K}$ and solves~\eqref{eq:Phi-delta}, every limit point of $Q_\delta(X,T)$ as $\delta\downarrow 0$ must equal $H(X,T)$; the implicit function theorem applied to $\Phi_\delta(q,T)-X=0$ around $(H,X,T,0)$ therefore yields $Q_\delta\to H$ in $C^\infty(\mathcal{K})$. Passing to the limit in~\eqref{eq:exterior-bds} gives the same exterior bounds for $H$.
\end{proof}

\section{Proof of the Whole-Line Precritical Entry Theorem}\label{app:entry}

Here we supply the complete proof of Theorem~\ref{thm:entry}.

\begin{proof}[Proof of Theorem~\ref{thm:entry}]
Put $w := v_\delta - Q_\delta$ and $E_j(T) := \|D^j w(\cdot,T)\|_2$ for $0\le j\le 3$ on the maximal smooth existence interval of $v_\delta$ intersected with $[-s_0,-1]$. Since $v_\delta(\cdot,-s_0) = Q_\delta(\cdot,-s_0)$, we have $w(\cdot,-s_0)=0$. Subtracting $(Q_\delta)_T + D G_\delta(Q_\delta) = 0$ from~\eqref{eq:rescaled-pde} and expanding $G_\delta(Q+w)-G_\delta(Q)$ to second order (using $G_\delta'=V_\delta$ and $G_\delta''=V_\delta'$) gives~\eqref{eq:w-eq-main}, namely
\begin{equation*}
  w_T + P_\delta w + D(Ww) = -P_\delta Q - DN,
\end{equation*}
with $N = w^2\int_0^1 (1-r)V_\delta'(Q+rw)\,dr$. At fixed $\delta>0$, both $v_\delta + u_c/(A\delta)$ and $Q_\delta + u_c/(A\delta)$ belong to $C_T H^m(\R)$ for every $m\ge 0$, so $w\in C_T H^m(\R)$ for all $m$, legitimating all integrations by parts below.

Differentiate~\eqref{eq:w-eq-main} $j$ times ($0\le j\le 3$) and pair in $L^2(\R)$ with $D^j w$. Because $P_\delta$ is skew-symmetric, $\langle D^j w, P_\delta D^j w\rangle = 0$, leaving
\begin{equation}\label{eq:entry-id}
\begin{split}
  \frac{1}{2}\frac{d}{dT}E_j^2
  &= -\langle D^j w, D^{j+1}(Ww)\rangle \\
  &\quad - \langle D^j w, D^j P_\delta Q\rangle
         - \langle D^j w, D^{j+1} N\rangle.
\end{split}
\end{equation}
We estimate each of the three pairings on any subinterval $[-s_0,T_1]\subset[-s_0,-S_*]$ where the bootstrap assumption
\begin{equation}\label{eq:boot-hyp}
  s^{\alpha_i} E_i(-s) \le B_i,
  \qquad \alpha_i = \frac{9}{4} + \frac{3i}{2},
  \qquad 0\le i\le 3,
\end{equation}
holds with constants $B_0,B_1,B_2,B_3\ge 1$ and $S_*\ge 1$ to be selected below.

\emph{1. Linearized transport.}---By Leibniz's rule,
\begin{equation*}
\begin{split}
  D^{j+1}(Ww)
  &= W D^{j+1} w + (j+1) DW\,D^j w \\
  &\quad + \sum_{\ell=2}^{j+1}\binom{j+1}{\ell} D^\ell W\,D^{j+1-\ell} w.
\end{split}
\end{equation*}
Integrating $\langle D^j w, W D^{j+1} w\rangle = -\frac{1}{2}\int DW|D^j w|^2\,dX$ by parts produces
\begin{equation*}
\begin{split}
  \langle D^j w, D^{j+1}(Ww)\rangle
  &= \Big(j+\frac{1}{2}\Big)\int_{\R} DW\,|D^j w|^2\,dX \\
  &\quad + \sum_{\ell=2}^{j+1}\binom{j+1}{\ell}
     \langle D^j w, D^\ell W\,D^{j+1-\ell} w\rangle.
\end{split}
\end{equation*}
Notice that $\|W\|_\infty$ never appears. Using~\eqref{eq:DW-lower} ($-DW\le 1/s$) on the diagonal term and~\eqref{eq:Q-precrit-bds} ($\|D^\ell W\|_\infty \le K_\ell s^{(1-3\ell)/2}$) plus~\eqref{eq:boot-hyp} on the off-diagonal terms (putting $i := j+1-\ell \in \{0,\dots,j-1\}$), we observe the exact exponent identity
\begin{equation*}
  \frac{1-3\ell}{2} - \alpha_{j+1-\ell}
  = \frac{1-3\ell}{2} - \frac{9}{4} - \frac{3}{2}(j+1-\ell)
  = -\alpha_j - 1.
\end{equation*}
Thus, with $\beta_j := j + 1/2$,
\begin{equation}\label{eq:entry-lin}
  -\langle D^j w, D^{j+1}(Ww)\rangle
  \le \frac{\beta_j}{s}E_j^2
      + E_j s^{-\alpha_j-1}\sum_{i<j} K_{ji} B_i,
\end{equation}
where the constants $K_{ji}$ depend only on the fixed datum $(a,b,d,\phi)$.

\emph{2. Dispersive source.}---By~\eqref{eq:Q-precrit-bds} and $s\ge 1$, $\delta\le 1$,
\begin{equation}\label{eq:entry-src}
\begin{split}
  \|D^j P_\delta Q\|_2
  &\le \frac{1}{12}\|D^{j+3} Q\|_2 + |\lambda|\delta\|D^{j+5} Q\|_2 \\
  &\le K_j s^{-\alpha_j-1}\big(1 + |\lambda|\delta s^{-3}\big)
   \le \widetilde{K}_j s^{-\alpha_j-1},
\end{split}
\end{equation}
with $\widetilde{K}_j$ independent of $B_i$, $S_*$, and $\delta$.

\emph{3. Nonlinear remainder without derivative loss.}---Freeze $s=-T\in[S_*,s_0]$ for a purely spatial estimate, and introduce the cusp-scaled variables
\begin{equation*}
\begin{split}
  Y &:= s^{-3/2} X, \qquad
  Z(Y) := s^3 w(s^{3/2}Y,-s), \\
  F(Y) &:= \delta Q(s^{3/2}Y,-s).
\end{split}
\end{equation*}
Direct scaling gives $\|\partial_Y^i Z\|_{L^2_Y} = s^{3 + 3i/2 - 3/4} E_i = s^{\alpha_i} E_i \le B_i$ for $0\le i\le 3$, so $\|Z\|_{H^3_Y} \le C_B$ and hence $\|Z\|_{W^{2,\infty}_Y} \le C'_B$ by Sobolev embedding. Moreover, $F$ has uniformly bounded derivatives through order four, independent of $s$, $\delta$, and $B_i$: for order zero, $|F(Y)| = |(\phi(\xi)-u_c)/A| \le K$; for $1\le m\le 4$,~\eqref{eq:Q-precrit-bds} and $\delta s^{1/2}\le (t_c/C)^{1/2}$ give
\begin{equation*}
  \|\partial_Y^m F\|_\infty
  = \delta s^{3m/2}\|D^m Q\|_\infty
  \le K_m \delta s^{1/2}
  \le K_m(t_c/C)^{1/2}.
\end{equation*}
In these variables, $N(s^{3/2}Y,-s) = s^{-6} n(F(Y),Z(Y))$, where
\begin{equation*}
  n(F,Z) := Z^2 \int_0^1 (1-r)
  \frac{a'(u_c + AF + rA\mu Z)}{a'_c}\,dr,
\end{equation*}
with $\mu := \delta s^{-3} \le (t_c/C)^{1/2} s^{-7/2} \le (t_c/C)^{1/2}$. Because $F$, $Z$, and $\mu$ stay in a bounded set depending only on $B := (B_0,B_1,B_2,B_3)$, all derivatives of $n(F,Z)$ through order four are bounded by a constant $K_B$ depending on $B$ (and the fixed datum), but independent of $s$ and $\delta$.

Expand $\partial_Y^{j+1}[n(F,Z)]$ for $0\le j\le 3$. The unique term containing $\partial_Y^{j+1} Z$ is $n_Z(F,Z)\partial_Y^{j+1} Z$. Since $\|\partial_Y(n_Z(F,Z))\|_\infty = \|n_{ZF} F_Y + n_{ZZ} Z_Y\|_\infty \le K_B$, integrating by parts gives
\begin{equation*}
\begin{split}
  \big|\langle \partial_Y^j Z, n_Z(F,Z)\partial_Y^{j+1} Z\rangle_{L^2_Y}\big|
  &= \frac{1}{2}\left|\int_{\R} \partial_Y(n_Z)\,|\partial_Y^j Z|^2\,dY\right| \\
  &\le K_B\|\partial_Y^j Z\|_{L^2_Y}^2
   \le K'_B\|\partial_Y^j Z\|_{L^2_Y}.
\end{split}
\end{equation*}
Every remaining term in $\partial_Y^{j+1}[n(F,Z)] - n_Z(F,Z)\partial_Y^{j+1} Z$ is a constant multiple of
\begin{equation*}
  (\partial_F^p\partial_Z^q n)(F,Z)
  \prod_{a=1}^p \partial_Y^{\gamma_a} F
  \prod_{b=1}^q \partial_Y^{\sigma_b} Z,
\end{equation*}
with $\gamma_a,\sigma_b\ge 1$, $\sum\gamma_a + \sum\sigma_b = j+1 \le 4$, and every $\sigma_b\le j\le 3$.
\begin{itemize}
  \item If $q=0$, then $n(F,Z)=Z^2\tilde{n}(F,Z)$ implies that $\partial_F^p n(F,Z)$ retains the factor $Z^2$, while $\gamma_a\le 4$ puts every $\partial_Y^{\gamma_a} F$ in $L^\infty_Y$; since $\|Z^2\|_{L^2_Y}\le \|Z\|_\infty\|Z\|_2 \le K_B$, the $L^2_Y$ norm is at most $K_B$.
  \item If $q\ge 1$, order $\sigma_1\ge\sigma_2\ge\cdots\ge\sigma_q\ge 1$. Because $\sum_{b=1}^q \sigma_b \le 4$, we have $\sigma_1\le 3$ while every other $\sigma_b$ ($b\ge 2$) satisfies $\sigma_b\le 2$. Placing $\partial_Y^{\sigma_1} Z$ in $L^2_Y$ and all remaining $\partial_Y^{\sigma_b} Z$ ($b\ge 2$) and $\partial_Y^{\gamma_a} F$ ($\gamma_a\le 3$) in $L^\infty_Y$ again bounds the $L^2_Y$ norm by $K_B$.
\end{itemize}
Hence Cauchy--Schwarz gives
\begin{equation*}
  \big|\langle \partial_Y^j Z, \partial_Y^{j+1}[n(F,Z)]\rangle_{L^2_Y}\big|
  \le K_B\|\partial_Y^j Z\|_{L^2_Y}.
\end{equation*}
Changing back to $X = s^{3/2} Y$ (with $D^j w = s^{-3-3j/2}\partial_Y^j Z$, $D^{j+1}N = s^{-6-3(j+1)/2}\partial_Y^{j+1}n$, $dX = s^{3/2}dY$, and $\|\partial_Y^j Z\|_{L^2_Y} = s^{9/4+3j/2}E_j$) yields
\begin{equation}\label{eq:entry-nl}
\begin{split}
  |\langle D^j w, D^{j+1} N\rangle_{L^2_X}|
  &\le K_B s^{-9-3j + 9/4 + 3j/2} E_j \\
  &= K_B s^{-\alpha_j - 1 - 7/2} E_j.
\end{split}
\end{equation}

\emph{4. Bootstrap closure.}---Combining~\eqref{eq:entry-id}, \eqref{eq:entry-lin}, \eqref{eq:entry-src}, and~\eqref{eq:entry-nl}, and passing through the regularization $(E_j^2+\nu^2)^{1/2}$ as $\nu\downarrow 0$, we obtain~\eqref{eq:entry-diff-ineq} (with $\widetilde{K}_j$ in place of $K_j$). Multiplying by the integrating factor $s^{\beta_j}$ and integrating from $T=-s_0$ (where $E_j(-s_0)=0$) to $T=-s$ gives
\begin{equation*}
  s^{\beta_j} E_j(-s)
  \le M_j \int_s^{s_0} r^{\beta_j - \alpha_j - 1}\,dr
  \le \frac{M_j}{\alpha_j - \beta_j} s^{\beta_j - \alpha_j},
\end{equation*}
where $M_j := \widetilde{K}_j + \sum_{i<j} K_{ji}B_i + K_B S_*^{-7/2}$ and $\alpha_j - \beta_j = 7/4 + j/2 > 0$. Thus
\begin{equation}\label{eq:boot-improved}
  s^{\alpha_j} E_j(-s)
  \le \frac{\widetilde{K}_j + \sum_{i<j} K_{ji} B_i + K_B S_*^{-7/2}}{\alpha_j - \beta_j}.
\end{equation}
Now fix $B_0, B_1, B_2, B_3 \ge 1$ inductively so that
\begin{equation*}
  B_j > 2\,\frac{\widetilde{K}_j + \sum_{i<j} K_{ji} B_i + 1}{\alpha_j - \beta_j},
  \qquad j=0,1,2,3.
\end{equation*}
This fixes $K_B$ independently of $S_*$ and $\delta$. Choose $S_*\ge 1$ so large that $K_B S_*^{-7/2} \le 1$. Then~\eqref{eq:boot-improved} strictly improves~\eqref{eq:boot-hyp} to $s^{\alpha_j} E_j(-s) < B_j/2$ for all $0\le j\le 3$.

For any $\delta>0$ with $s_0 > S_*$, let $T_*\in[-s_0,-S_*]$ be the supremum of times $T_1\in[-s_0,-S_*]$ on which the smooth solution exists and satisfies~\eqref{eq:boot-hyp}. Since $E_j(-s_0)=0$, $T_*>-s_0$. On $[-s_0,T_*)$, Lemma~\ref{lem:1D-interp} (\eqref{eq:agmon}) gives~\eqref{eq:entry-Linf}:
\begin{equation*}
\begin{split}
  \|w(-s)\|_\infty &\le \sqrt{2}(B_0 B_1)^{1/2} s^{-3}, \\
  \|Dw(-s)\|_\infty &\le \sqrt{2}(B_1 B_2)^{1/2} s^{-9/2}.
\end{split}
\end{equation*}
Together with~\eqref{eq:Q-precrit-bds} and $|Q_\delta|\le K/\delta$, this bounds $\|v_\delta\|_\infty + \|Dv_\delta\|_\infty$ (hence $\|u\|_\infty + \|u_x\|_\infty$) uniformly at fixed $\delta$ on $[-s_0,T_*)$. By Lemma~\ref{lem:continuation}, $v_\delta$ extends smoothly past $T_*$; continuity of $E_j$ and the strict improvement $s^{\alpha_j}E_j \le B_j/2 < B_j$ force $T_* = -S_*$, proving~\eqref{eq:entry-H3} and~\eqref{eq:entry-Linf}.
\end{proof}

\section{Spatial Tail Derivatives of $U-H$ and Residual Tail Estimates}\label{app:tails}

We prove Proposition~\ref{prop:tails} and finish the term-by-term verification of~\eqref{eq:Rdelta-tail} in Proposition~\ref{prop:residual}.

\begin{proof}[Proof of Proposition~\ref{prop:tails}]
Fix $M>0$ and $L\ge 1$. Because $Z_0 = U - H$ is smooth on the compact annulus $\{R_{\mathrm{ext}}(M)\le |X|\le R_*\}\times[-L,M]$ for any fixed $R_*$, it suffices to prove~\eqref{eq:tail-derivs} for $|X_*|=r\ge R_* := \max(2R_{\mathrm{ext}}(M),2)$.

Fix such an $X_*$ with $|X_*|=r\ge R_*$ and any $T\in[-L,M]$. Define the local variable $y\in[-1,1]$ by $X = X_* + r^{-1/6}y$, so that $|X| \in [r/2, 3r/2]$ throughout $y\in[-1,1]$, and put
\begin{equation*}
  Z_0(X,T) = r^{-2} z(y).
\end{equation*}
Then $\partial_X = r^{1/6}\partial_y$ and $D^j Z_0(X,T) = r^{-2+j/6} z^{(j)}(y)$. By~\eqref{eq:DL-bound}, $M_0 := \|z\|_{L^\infty([-1,1])} \le 4 K_0$.

Multiply the string equation~\eqref{eq:string} by $240$ to write it as
\begin{equation}\label{eq:string-240}
  D^4 U + 10(DU)^2 + 20 U D^2 U + 40(U^3 - 6TU + 6X) = 0.
\end{equation}
Substitute $U = H + r^{-2}z$, cancel $H^3 - 6TH + 6X = 0$, and multiply the resulting equation by $r^{4/3}$:
\begin{equation}\label{eq:z-rescaled-ode}
\begin{split}
  z^{(4)}
  &+ \big(20 r^{-1/3} H + 20 r^{-7/3} z\big) z''
   + 10 r^{-7/3}(z')^2 \\
  &+ 20 r^{-1/2} (DH)\, z'
   + 40\big(3 r^{-2/3} H^2 - 6 r^{-2/3} T\big) z \\
  &+ 20 r^{-2/3}(D^2 H)\,z
   + 120 r^{-8/3} H z^2 + 40 r^{-14/3} z^3 \\
  &= -r^{4/3}\big[D^4 H + 10(DH)^2 + 20 H D^2 H\big].
\end{split}
\end{equation}
Recall from Proposition~\ref{prop:exterior} that $|D^m H| \le K_{L,M,m} r^{1/3-m}$ ($m\ge 0$) uniformly on $|X|\in[r/2,3r/2]$ and $T\in[-L,M]$. Inspecting every coefficient in~\eqref{eq:z-rescaled-ode}:
\begin{itemize}
  \item $r^{-1/3} H = O_{L,M}(1)$, $r^{-1/2} DH = O_{L,M}(r^{-7/6})$, $r^{-2/3} H^2 = O_{L,M}(1)$, $r^{-2/3} T = O_{L,M}(r^{-2/3})$, and $r^{-2/3} D^2 H = O_{L,M}(r^{-7/3})$;
  \item on the right-hand side, $r^{4/3} D^4 H = O_{L,M}(r^{-7/3})$, $r^{4/3}(DH)^2 = O_{L,M}(1)$, and $r^{4/3} H D^2 H = O_{L,M}(1)$.
\end{itemize}
Moreover, each differentiation $\partial_y = r^{-1/6} D$ applied to $D^m H$ gains an extra factor $r^{-7/6}$, so all coefficients and source terms in~\eqref{eq:z-rescaled-ode}, together with their first three $y$-derivatives, are uniformly bounded by $K_{L,M}$ independently of $r\ge R_*$ and $T\in[-L,M]$.

Put $N_4 := \|z^{(4)}\|_{L^\infty([-1,1])}$. Because $\|z\|_\infty\le 4K_0$, Eq.~\eqref{eq:z-rescaled-ode} implies
\begin{equation}\label{eq:N4-bound1}
  N_4 \le K_{L,M}\big(1 + \|z'\|_\infty^2 + \|z''\|_\infty\big).
\end{equation}
To interpolate $z', z'', z'''$ between $z$ and $z^{(4)}$ on $[-1,1]$, fix any $y\in[-1,1]$ and any step $h\in(0,1/3]$. Choose $\sigma=+1$ if $y\le 0$ and $\sigma=-1$ if $y>0$, so that all four sample points $y + k\sigma h$ ($k=0,1,2,3$) lie inside $[-1,1]$. By Taylor's formula around $y$,
\begin{equation*}
  z(y+k\sigma h) - z(y)
  = \sum_{j=1}^3 \frac{k^j}{j!}(\sigma h)^j z^{(j)}(y) + \mathcal{R}_k,
  \qquad k=1,2,3,
\end{equation*}
with $|\mathcal{R}_k| \le \frac{(3h)^4}{24}N_4$. The fixed $3\times 3$ matrix $V_{kj} = k^j/j!$ ($1\le k,j\le 3$) is invertible (its determinant is $\frac{1}{12}\det(k^j) = 1$). Inverting $V$ gives a universal constant $C_0>0$ such that
\begin{equation}\label{eq:vandermonde}
  \|z^{(j)}\|_{L^\infty([-1,1])}
  \le C_0\big(h^{-j} M_0 + h^{4-j} N_4\big),
  \qquad j=1,2,3.
\end{equation}
Setting $h := \frac{1}{3}(1+N_4)^{-1/4} \in (0,1/3]$ yields $\|z'\|_\infty \le C_1(M_0+1)(1+N_4)^{1/4}$ and $\|z''\|_\infty \le C_2(M_0+1)(1+N_4)^{1/2}$. Substituting these into~\eqref{eq:N4-bound1} gives
\begin{equation*}
  N_4 \le K'_{L,M}(1 + N_4)^{1/2},
\end{equation*}
which forces $N_4 \le K''_{L,M}$. Feeding this bound back into~\eqref{eq:vandermonde} bounds $\|z^{(j)}\|_{L^\infty([-1,1])} \le K'''_{L,M}$ for all $0\le j\le 4$.

Finally, differentiating~\eqref{eq:z-rescaled-ode} successively once, twice, and three times with respect to $y$ expresses $z^{(5)}$, $z^{(6)}$, and $z^{(7)}$ as polynomials in lower derivatives of $z$ with uniformly bounded coefficients, proving $\|z^{(j)}\|_{L^\infty([-1,1])} \le K_{L,M,j}$ for $0\le j\le 7$. Evaluating at $y=0$ gives $|D^j Z_0(X_*,T)| = r^{-2+j/6}|z^{(j)}(0)| \le K_{L,M,j}|X_*|^{-2+j/6}$ and establishes~\eqref{eq:tail-derivs}.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:residual}]
It remains to verify~\eqref{eq:Rdelta-tail} for $0\le j\le 2$ and $r := |X|\ge 2R$, uniformly for $T\in[-L,M]$ and small $\delta$. By~\eqref{eq:pdelta-unif}, $|\delta(Q_\delta + \theta Z_0)|\le K_{L,M}$ for $\theta\in[0,1]$, so~\eqref{eq:Vdelta-bds} gives $|V_\delta(Q_\delta+Z_0)|\le K_{L,M} r^{1/3}$ and $|V_\delta^{(m)}(Q_\delta+\theta Z_0)|\le K_{L,M,m}\delta^{m-1}$ for $m\ge 1$. Together with~\eqref{eq:exterior-bds} ($|D^m Q_\delta| + |D^m H| \le K_{L,M,m} r^{1/3-m}$) and~\eqref{eq:tail-derivs} ($|D^m Z_0|\le K_{L,M,m} r^{-2+m/6}$, $0\le m\le 7$), we check every term of $D^j R_\delta$ ($0\le j\le 2$) in~\eqref{eq:Rdelta-exact}--\eqref{eq:Z0t-exact}:
\begin{enumerate}
  \item \emph{Term $V_\delta(Q_\delta+Z_0)DZ_0$:} Set $A_\delta := V_\delta(Q_\delta+Z_0)$. Then $|A_\delta|\le K_{L,M} r^{1/3}$, $|D A_\delta| = |V_\delta' D(Q_\delta+Z_0)| \le K_{L,M} r^{-2/3}$, and $|D^2 A_\delta| \le K_{L,M}(\delta r^{-4/3} + r^{-5/3}) \le K_{L,M} r^{-4/3}$. By Leibniz's rule, for $0\le j\le 2$,
  \begin{equation*}
    |D^j(A_\delta DZ_0)|
    \le K_{L,M}\sum_{m=0}^j r^{1/3-m}\,r^{-2+(j-m+1)/6}
    \le K'_{L,M} r^{-7/6},
  \end{equation*}
  the worst exponent occurring at $j=2, m=0$ ($1/3 - 2 + 3/6 = -7/6$).
  \item \emph{Term $[V_\delta(Q_\delta+Z_0) - V_\delta(Q_\delta)]DQ_\delta$:} Write this as $Z_0 M_\delta DQ_\delta$, where $M_\delta := \int_0^1 V_\delta'(Q_\delta + \theta Z_0)\,d\theta$ satisfies $|D^m M_\delta|\le K_{L,M}$ for $0\le m\le 2$. Since $|D^m(DQ_\delta)|\le K_{L,M} r^{-2/3-m}$ and $|D^m Z_0|\le K_{L,M} r^{-2+m/6}$, every term in $D^j(Z_0 M_\delta DQ_\delta)$ ($0\le j\le 2$) is bounded by $K_{L,M} r^{-2+j/6} r^{-2/3} \le K_{L,M} r^{-7/3}$.
  \item \emph{Term $(Z_0)_T$ from~\eqref{eq:Z0t-exact}:} For $0\le j\le 2$:
  \begin{align*}
    |D^j(H DZ_0)| &\le K_{L,M} r^{1/3} r^{-2+(j+1)/6} \le K_{L,M} r^{-7/6}, \\
    |D^j(Z_0 DH)| &\le K_{L,M} r^{-2+j/6} r^{-2/3} \le K_{L,M} r^{-7/3}, \\
    |D^j(Z_0 DZ_0)| &\le K_{L,M} r^{-2} r^{-2+(j+1)/6} \le K_{L,M} r^{-7/2}, \\
    |D^{j+3} H| &\le K_{L,M} r^{1/3-(j+3)} \le K_{L,M} r^{-8/3}, \\
    |D^{j+3} Z_0| &\le K_{L,M} r^{-2+(j+3)/6} \le K_{L,M} r^{-7/6}.
  \end{align*}
  \item \emph{Dispersive term $P_\delta(Q_\delta+Z_0)$:} For $0\le j\le 2$,
  \begin{align*}
    |D^{j+3} Q_\delta| + |\lambda|\delta|D^{j+5} Q_\delta|
      &\le K_{L,M} r^{-8/3}, \\
    |D^{j+3} Z_0|
      &\le K_{L,M} r^{-2+(j+3)/6} \le K_{L,M} r^{-7/6}, \\
    |\lambda|\delta|D^{j+5} Z_0|
      &\le K_{L,M} r^{-2+(j+5)/6} \le K_{L,M} r^{-5/6}.
  \end{align*}
\end{enumerate}
Every term is bounded by $K_{L,M} r^{-5/6}$, completing the proof of~\eqref{eq:Rdelta-tail} and hence of Proposition~\ref{prop:residual}.
\end{proof}

\section{Fixed-Window $H^2$ Energy Estimates and Cutoff Justification}\label{app:H2}

In this appendix we prove Proposition~\ref{prop:stage2-energy} and the cutoff energy lemma used in Theorem~\ref{thm:uniqueness}.

\begin{proof}[Proof of Proposition~\ref{prop:stage2-energy}]
Work on a subinterval $[-S,T_1]\subset[-S,M]$ where the smooth solution $v_\delta$ exists and $E(T) = \big(\sum_{j=0}^2\|D^j e(\cdot,T)\|_2^2\big)^{1/2} \le 1$, with $e = v_\delta - p_\delta$. At each fixed $\delta$, we have $v_\delta + u_c/(A\delta)\in C_T H^m(\R)$ for all $m$ and $p_\delta + u_c/(A\delta)\in C_T H^7(\R)$, so $e\in C([-S,T_1];H^7(\R))$ and $\partial_T e\in C([-S,T_1];H^2(\R))$. Consequently $D^j(P_\delta e)\in C_T L^2(\R)$ for $0\le j\le 2$ (requiring $D^7 e\in L^2$), and direct integration by parts gives $\langle D^j e, P_\delta D^j e\rangle = 0$ without needing mollification.

By~\eqref{eq:agmon}, $E\le 1$ implies $\|e\|_\infty + \|De\|_\infty \le 2\sqrt{2}$. Combined with~\eqref{eq:pdelta-unif} (applied with $L=S$), the argument $u_c + A\delta(p_\delta + \theta e)$ lies in a fixed compact set independent of $\delta$ for all $\theta\in[0,1]$. Hence~\eqref{eq:Vdelta-bds} gives $|V_\delta^{(m)}(p_\delta + \theta e)|\le K_{S,M}\delta^{m-1}\le K_{S,M}$ for $1\le m\le 3$, and $\|D p_\delta\|_{W^{2,\infty}} \le K_{S,M}$.

Put $F := V_\delta(p_\delta + e)$. Although $\|F\|_\infty$ need not stay bounded as $\delta\downarrow 0$, its derivatives satisfy
\begin{equation}\label{eq:DF-bds}
  \|DF\|_\infty = \|V_\delta'(p_\delta+e)(Dp_\delta + De)\|_\infty \le K_{S,M},
\end{equation}
and the second derivative splits as
\begin{equation}\label{eq:D2F-split}
\begin{split}
  D^2 F &= \underbrace{V_\delta''(p_\delta+e)(Dp_\delta+De)^2
           + V_\delta'(p_\delta+e)D^2 p_\delta}_{=: G_1} \\
        &\quad + \underbrace{V_\delta'(p_\delta+e)D^2 e}_{=: G_2},
\end{split}
\end{equation}
where $\|G_1\|_\infty \le K_{S,M}$ and $\|G_2\|_2 \le K_{S,M}\|D^2 e\|_2 \le K_{S,M} E$.

Differentiate~\eqref{eq:e-pde} $j$ times ($j=0,1,2$) and pair with $D^j e$ in $L^2(\R)$. We bound the principal transport pairings $\langle D^j e, D^j(F De)\rangle$:
\begin{itemize}
  \item For $j=0$: $\langle e, F De\rangle = -\frac{1}{2}\int DF\,e^2\,dX$, bounded in modulus by $K_{S,M} E^2$ via~\eqref{eq:DF-bds}.
  \item For $j=1$: $\langle De, F D^2 e + DF\,De\rangle = \frac{1}{2}\int DF\,(De)^2\,dX$, bounded in modulus by $K_{S,M} E^2$.
  \item For $j=2$: integrating $\langle D^2 e, F D^3 e\rangle = -\frac{1}{2}\int DF\,(D^2 e)^2\,dX$ by parts gives
  \begin{equation*}
    \langle D^2 e, D^2(F De)\rangle
    = \frac{3}{2}\int_{\R} DF\,(D^2 e)^2\,dX
      + \langle D^2 e, D^2 F\,De\rangle.
  \end{equation*}
  Using~\eqref{eq:D2F-split}, $\|De\|_\infty\le 2\sqrt{2}$, and $\|De\|_2\le E$,
  \begin{equation*}
    \|D^2 F\,De\|_2
    \le \|G_1\|_\infty\|De\|_2 + \|G_2\|_2\|De\|_\infty
    \le K_{S,M} E,
  \end{equation*}
  so $|\langle D^2 e, D^2(F De)\rangle| \le K'_{S,M} E^2$.
\end{itemize}

Next consider the speed-difference forcing on the right-hand side of~\eqref{eq:e-pde}:
\begin{equation*}
  -\big[V_\delta(p_\delta+e) - V_\delta(p_\delta)\big] D p_\delta
  = -e\,\Phi_\delta\,D p_\delta,
\end{equation*}
where $\Phi_\delta := \int_0^1 V_\delta'(p_\delta+\theta e)\,d\theta$. By~\eqref{eq:pdelta-unif} and~\eqref{eq:Vdelta-bds}, $\|\Phi_\delta\|_\infty + \|D\Phi_\delta\|_\infty \le K_{S,M}$, while
\begin{equation*}
\begin{split}
  D^2\Phi_\delta
  &= \int_0^1 \big[V_\delta'''(p_\delta+\theta e)(Dp_\delta+\theta De)^2 \\
  &\qquad\quad + V_\delta''(p_\delta+\theta e)D^2 p_\delta\big]\,d\theta \\
  &\quad + \left(\int_0^1 \theta V_\delta''(p_\delta+\theta e)\,d\theta\right) D^2 e
   =: H_1 + H_2,
\end{split}
\end{equation*}
with $\|H_1\|_\infty \le K_{S,M}$ and $\|H_2\|_2 \le K_{S,M} E$. Applying Leibniz's rule to $D^j(e\,\Phi_\delta\,Dp_\delta)$ for $0\le j\le 2$, every term contains either a factor $D^k e$ ($0\le k\le 2$, placed in $L^2$) or the factor $H_2$ (placed in $L^2$, multiplying $e\,Dp_\delta$ in $L^\infty$), with all remaining factors bounded in $L^\infty$ by $K_{S,M}$ (using $\|Dp_\delta\|_{W^{2,\infty}}\le K_{S,M}$). Hence
\begin{equation*}
  \|e\,\Phi_\delta\,Dp_\delta\|_{H^2(\R)} \le K_{S,M} E.
\end{equation*}

Summing the identities for $j=0,1,2$ and applying Cauchy--Schwarz to the residual pairing $\sum_{j=0}^2 \langle D^j e, D^j R_\delta\rangle$ yields
\begin{equation*}
  \frac{1}{2}\frac{d}{dT} E^2 \le K_{S,M} E^2 + E\|R_\delta\|_{H^2(\R)}.
\end{equation*}
Regularizing $E$ as $(E^2+\nu^2)^{1/2}$ and sending $\nu\downarrow 0$ proves~\eqref{eq:E-ode}.
\end{proof}

Finally, we justify the $L^2$ energy identity~\eqref{eq:uniq-energy} in the presence of the unbounded transport speed $U(X,T) = O(\japair{X}^{1/3})$.

\begin{lemma}[Cutoff energy identity for unbounded background speed]\label{lem:cutoff-energy}
Under the hypotheses of Theorem~\ref{thm:uniqueness}, $w = Y - U$ satisfies~\eqref{eq:uniq-energy} on $(-\infty,T_1]$.
\end{lemma}

\begin{proof}
Fix any compact interval $[T_a,T_b]\subset(-\infty,T_1]$. By Proposition~\ref{prop:exterior}, Proposition~\ref{prop:tails}, and smoothness of $U$, there exists $K = K(T_a,T_b) > 0$ such that
\begin{equation}\label{eq:U-growth-uniq}
  |U(X,T)| \le K\japair{X}^{1/3}, \qquad
  |DU(X,T)| \le K
\end{equation}
throughout $\R\times[T_a,T_b]$. Choose a fixed cutoff $\chi\in C_c^\infty(\R;[0,1])$ equal to $1$ on $[-1,1]$ and $0$ outside $[-2,2]$, and set $\chi_N(X) := \chi(X/N)$ for $N\ge 1$, so that $|D\chi_N(X)|\le C N^{-1}\mathbf{1}_{N\le |X|\le 2N}$.

Multiply~\eqref{eq:uniq-pde} by $\chi_N w$ and integrate over $\R\times[T_a,T_b]$. Because $\chi_N$ is compactly supported, all spatial integrations by parts are exact:
\begin{equation*}
\begin{split}
  \int_{\R} \chi_N w\,D(Uw)\,dX
  &= \frac{1}{2}\int_{\R} \chi_N DU\,w^2\,dX
     - \frac{1}{2}\int_{\R} (D\chi_N) U w^2\,dX, \\
  \int_{\R} \chi_N w\,D\!\left(\frac{1}{2}w^2\right)dX
  &= -\frac{1}{3}\int_{\R} (D\chi_N) w^3\,dX.
\end{split}
\end{equation*}
Therefore,
\begin{equation}\label{eq:cutoff-int}
\begin{split}
  \frac{1}{2}\int_{\R} \chi_N w(T_b)^2\,dX
  &- \frac{1}{2}\int_{\R} \chi_N w(T_a)^2\,dX \\
  &= -\frac{1}{2}\int_{T_a}^{T_b}\!\int_{\R} \chi_N DU\,w^2\,dX\,dT \\
  &\quad + \frac{1}{2}\int_{T_a}^{T_b}\!\int_{\R} (D\chi_N)U w^2\,dX\,dT \\
  &\quad + \frac{1}{3}\int_{T_a}^{T_b}\!\int_{\R} (D\chi_N) w^3\,dX\,dT \\
  &\quad - \frac{1}{12}\int_{T_a}^{T_b}\!\int_{\R} \chi_N w D^3 w\,dX\,dT.
\end{split}
\end{equation}
Estimate the three error integrals as $N\to\infty$:
\begin{itemize}
  \item By~\eqref{eq:U-growth-uniq}, $|(D\chi_N)U| \le C K N^{-1}(2N+1)^{1/3} \le C' K N^{-2/3}$ on $\supp(D\chi_N)$, so the $U$-flux integral is at most $O(N^{-2/3})\int_{T_a}^{T_b}\|w\|_2^2\,dT \to 0$.
  \item Since $w\in C([T_a,T_b];H^3(\R))\hookrightarrow L^\infty$, the cubic flux integral is at most $O(N^{-1})\int_{T_a}^{T_b}\|w\|_\infty\|w\|_2^2\,dT \to 0$.
  \item Since $w\in C([T_a,T_b];H^3(\R))$, $w D^3 w \in L^1(\R\times[T_a,T_b])$, so dominated convergence yields
  \begin{equation*}
    \lim_{N\to\infty}\int_{T_a}^{T_b}\!\int_{\R} \chi_N w D^3 w\,dX\,dT
    = \int_{T_a}^{T_b}\!\int_{\R} w D^3 w\,dX\,dT = 0.
  \end{equation*}
\end{itemize}
Passing to the limit $N\to\infty$ in the remaining terms of~\eqref{eq:cutoff-int} by dominated convergence (using~\eqref{eq:U-growth-uniq}) yields
\begin{equation*}
  \frac{1}{2}\|w(T_b)\|_2^2 - \frac{1}{2}\|w(T_a)\|_2^2
  = -\frac{1}{2}\int_{T_a}^{T_b}\!\int_{\R} DU\,w^2\,dX\,dT.
\end{equation*}
Since $w\in C^1([T_a,T_b];L^2(\R))$ and $T\mapsto \int DU\,w^2\,dX$ is continuous, differentiating in $T_b$ proves~\eqref{eq:uniq-energy}.
\end{proof}

\twocolumngrid

\end{document}